\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\eps}{\varepsilon}
\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\hl}{\hat\lambda}
\newcommand{\cH}{\mathcal H}

\newcommand{\cD}{\mathcal D}
\newcommand{\cW}{\mathcal W}
\newcommand{\cR}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\newcommand{\vk}{\varkappa_N}
\newcommand{\sh}{\mathrm s}
\newcommand{\ch}{\mathrm c}

\begin{document}

\title[Limits of central configurations with small equal satellites]{Non-coalescent limits of central configurations with $N\ge 9$ small equal satellites are regular polygons}

\author{Chih-Yao Wu}
\email{andersonwu2000@gmail.com}

\subjclass[2020]{70F10, 70F15}
\keywords{central configurations, $1+N$ body problem, small satellites, regular polygon}

\begin{abstract}
We consider planar central configurations formed by a body of unit mass and $N$ satellites of equal mass $\eps$. For $N\ge9$ we prove that every non-coalescent limit as $\eps\to0$ is a regular polygon centred at the primary, answering the first part of Problem~14 of Albouy, Cabral and Santos. In fact the configurations in any such convergent sequence are eventually regular. The main estimate controls the largest angular gap of an arbitrary set of $N$ distinct points on the circle by the residual in the limiting tangential equations. For positive masses we prove a dichotomy. After normalizing the largest satellite radius to one, either the configuration is regular or, for fixed $N$ and sufficiently small $\eps$, the least distance $\delta$ between satellites is of order $\eps^{1/3}$. We give explicit bounds in both directions, and for fixed $N$ we determine the possible limits of $\delta/\eps^{1/3}$ for the configurations that are not regular; in particular $\delta^3/\eps<\frac23$ for these configurations when $\eps$ is small, and the constant $\frac23$ is optimal.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
A configuration of point masses in the plane is \emph{central} if the Newtonian acceleration of every body is a common multiple of its position relative to the centre of mass. In their list of open problems on the classical $n$-body problem, Albouy, Cabral and Santos~\cite{ACS} state the following.

\begin{quote}
\textbf{Problem 14 -- Jaume Llibre --} ``Consider the planar central configurations of $N$ bodies of mass $\epsilon$ and a body of unit mass. Consider their non-coalescent limits when $\epsilon\to 0$. If $N\geq 9$, should the infinitesimal bodies form a regular polygon? If $N\leq 8$, are the limiting central configurations necessarily symmetric?''
\end{quote}

In the comments of~\cite{ACS}, \emph{non-coalescent} means that the infinitesimal bodies all have distinct limiting positions. The comments attribute the first results to Hall~\cite{Hall}, for $N=2$, $N=3$ and very large $N$, and record a positive answer for all $N>\exp(73)$ by Casasayas, Llibre and Nunes~\cite{CLN} and for $N=4$ by Albouy and Fu~\cite{AF}. Relative equilibria with a dominant mass, and the limits of their small bodies, were also studied by Moeckel~\cite{Moeckel}.

Cors, Llibre and Oll\'e~\cite{CLO} conjectured, on the basis of numerical computations, that for $N\ge9$ the regular polygon is the only non-coalescent limit. We prove that all non-coalescent limits are regular for $N\ge9$. The symmetry question for $N\le8$ has a different character. Huangfu and Meng~\cite{HM} prove reflection symmetry of the limiting configurations for $5\le N\le8$ with computer-assisted verification.

\subsection{Results}
Throughout, the central body (the \emph{primary}) has mass $1$ and is placed at the origin of $\mathbb R^2=\mathbb C$, and the $N$ \emph{satellites} have mass $\eps>0$ and positions $q_1,\dots,q_N$.

The limiting problem lives on the unit circle. Let $N\ge 3$ and let $\theta_0<\theta_1<\dots<\theta_{N-1}<\theta_0+2\pi$ be the angles of $N$ distinct points of the unit circle, extended by $\theta_{i+N}=\theta_i+2\pi$. Put
\[
 h=\frac{2\pi}N,\qquad s=\max_{0\le i<N}(\theta_{i+1}-\theta_i),
\]
so that $s$ is the largest gap between cyclically consecutive points. For $0<d<2\pi$ let
\begin{equation}\label{eq:fK}
 K(d)=\frac{\cos(d/2)}{4\sin^2(d/2)},\qquad f(d)=K(d)-\sin d,
\end{equation}
and for $i\ne j$ let $d_{ij}\in(0,2\pi)$ be the representative of $\theta_j-\theta_i$ modulo $2\pi$. The \emph{tangential force} at the $i$-th point and its largest size are
\begin{equation}\label{eq:F}
 F_i=\sum_{j\ne i} f(d_{ij}),\qquad E=\max_i |F_i| .
\end{equation}
Every non-coalescent limit of Problem~14, normalised to the unit circle, satisfies $E=0$ (Proposition~\ref{prop:limit}).

\begin{theorem}[Largest gap]\label{thm:A}
Let $N\ge 9$. For every set of $N$ distinct points of the unit circle,
\[
 0\le s-h\le 84E ,
\]
where the upper bound is strict if $E>0$. If $E/N\le1/648$, the root mean square displacement from a regular polygon satisfies
\[
 \min_{\varphi\in\mathbb R}\Big(\frac1N\sum_{i=0}^{N-1}(\theta_i-ih-\varphi)^2\Big)^{1/2}
 \le \frac{E}{N/170+7(N-9)/200}\le\frac{170E}N .
\]
\end{theorem}

When $E=0$ the largest gap equals the mean gap $h$, so all gaps are equal and the points form a regular $N$-gon.

\begin{theorem}[Problem 14 for $N\ge 9$]\label{thm:B}
Let $N\ge 9$ and let $\eps_n>0$ with $\eps_n\to0$. For each $n$ let $q^{(n)}=(q^{(n)}_1,\dots,q^{(n)}_N)$ be the satellite positions of a planar central configuration of the primary and $N$ satellites of mass $\eps_n$. Assume $q^{(n)}_i\to p_i$ for every $i$, where the $p_i$ are pairwise distinct and $\max_i|p_i|=1$. Then $p_1,\dots,p_N$ are the vertices of a regular $N$-gon inscribed in the unit circle. Moreover, there is $n_0$ such that for every $n\ge n_0$ the points $q^{(n)}_1,\dots,q^{(n)}_N$ are the vertices of a regular $N$-gon centred at the primary.
\end{theorem}

Conversely, the regular $N$-gon centred at the primary is a central configuration for every $N\ge2$ and $\eps>0$ (Proposition~\ref{prop:regular}), so the regular polygon occurs as a non-coalescent limit.

To see why the satellites become exactly regular before we take the limit, fix a planar central configuration of the primary and $N$ satellites of mass $\eps>0$, and measure distances in units of its largest satellite radius. Put
\[
 R_*=\max_i |q_i|,\qquad \delta=\frac{\min_{i\ne j}|q_i-q_j|}{R_*},\qquad \cH_N=\sum_{k=1}^N\frac1k .
\]
A pair at normalized distance $d$ exerts a mutual acceleration of order $\eps/d^2$, while a smooth external field varies by order $d$ near the unit circle. Balancing these two quantities gives the scale $\eps^{1/3}$. The next two results quantify what happens on either side of this scale.

\begin{theorem}[Uniform criterion]\label{thm:C}
Let $N\ge9$ and $\eps>0$, and let $q$ be a planar central configuration of the primary and $N$ satellites of mass $\eps$, with $R_*$ and $\delta$ as above. If $\delta^3/\eps\ge10^5$, then the satellites form a regular $N$-gon of radius $R_*$ centred at the primary.
\end{theorem}

\begin{theorem}[Separation]\label{thm:D}
Let $N\ge9$ and $\eps>0$ with $2400N\cH_N\eps\le1$, and let $q$ be as in Theorem~\ref{thm:C}. Then
\[
 \frac{\delta^3}{\eps}\ge\frac1{60N^2\sqrt{\cH_N}} .
\]
If the satellites do not form a regular $N$-gon centred at the primary, the same ratio is strictly less than $10^5$.
\end{theorem}

Theorem~\ref{thm:C} uses the same sufficient constant for every $N$. For fixed $N$, the two theorems give a dichotomy as $\eps\to0$. The regular polygon has separation $2\sin(\pi/N)$. Once $2400N\cH_N\eps\le1$, every other configuration satisfies $(60N^2\sqrt{\cH_N})^{-1}\le\delta^3/\eps<10^5$. The second possibility occurs for every $N\ge9$, since Moulton's theorem~\cite{Moulton} provides collinear central configurations at every positive mass.

The next theorem determines, for fixed $N$, the possible limits of $\delta/\eps^{1/3}$. For $m\ge1$ let
\[
 \mathcal E_m(y)=\frac32\sum_{i=1}^my_i^2+\sum_{1\le i<j\le m}\frac1{y_j-y_i}\qquad(y_1<\dots<y_m).
\]
It has a unique minimiser $Y^{(m)}$ (Lemma~\ref{lem:profile1}); for $m\ge2$ let $d_m$ be the least distance between the points $Y^{(m)}_1,\dots,Y^{(m)}_m$. Then $d_2^3=\frac23$, $d_3^3=\frac5{12}$, $d_2>d_3>d_4>\cdots$, and $3d_m^3>8/m^2$ for $m\ge3$ (Lemma~\ref{lem:profile2}).

\begin{theorem}[Closest approach]\label{thm:E}
Let $N\ge9$.
\begin{enumerate}
\item[(i)] Let $\eps_n\to0$, and for each $n$ let $q^{(n)}$ be a central configuration of the primary and $N$ satellites of mass $\eps_n$ that is not a regular $N$-gon centred at the primary. If the normalised positions $q^{(n)}_i/R_*^{(n)}$ converge for every $i$, then at least two of the limits coincide, and $\delta_n/\eps_n^{1/3}\to d_m$, where $m$ is the largest number of satellites with a common limit.
\item[(ii)] For every $2\le m\le N$ there are such configurations with $\eps_n\to0$ and $\delta_n/\eps_n^{1/3}\to d_m$.
\item[(iii)] There is $\eps_N>0$ such that every central configuration with $0<\eps<\eps_N$ whose satellites are not the vertices of a regular $N$-gon centred at the primary satisfies
\[
 \frac8{3N^2}<\frac{\delta^3}\eps<\frac23 .
\]
\end{enumerate}
\end{theorem}

By~(ii) with $m=2$ the constant $\frac23$ in~(iii) cannot be lowered, and by~(ii) with $m=N$ no lower bound larger than $d_N^3$ holds. In particular, $\delta^3\ge\frac23\eps$ forces the regular polygon once $\eps<\eps_N$. The threshold $\eps_N$ depends on $N$, even under the hypothesis of Theorem~\ref{thm:D}: Proposition~\ref{prop:rosette} gives configurations of two interlaced regular polygons, a family studied by Lei and Santoprete~\cite{LS}, with $N\to\infty$, $N\cH_N\eps\to0$ and $\delta^3/\eps$ tending to a number larger than $\frac43$.

Moeckel~\cite{MoeckelClusters} derived limiting equations for clusters of small masses. In a related setting, Moczurad and Zgliczy\'nski~\cite[Theorem~11]{MZ} obtain a cube-root expansion for clusters continued from non-degenerate restricted equilibria. For a single primary the restricted equilibria on the unit circle form a continuum; the proof of Theorem~\ref{thm:E} rests instead on the a priori bounds of Theorems~\ref{thm:C} and~\ref{thm:D}.

\subsection{Method}
We prove Theorem~\ref{thm:A} by testing the forces $F_i$ against two families of weights. If $s\le\pi/3$, the weights are the angular displacements from the best-fitting regular polygon, and the resulting quadratic form is the difference of a repulsive part $W$ and a term $r\Gamma$ coming from the centre-of-mass term in~\eqref{eq:F} (Lemma~\ref{lem:WrB}). For the first three layers of neighbours we compare the averaged displacements with a periodic piecewise linear function, and a pairing of ascending and descending pieces at equal heights (Lemma~\ref{lem:profile}) bounds $W$ by a quadratic form whose Fourier multipliers are non-negative. To bound $r\Gamma$ we use an integral inequality for a uniformly distributed angle and an arbitrary displacement (Lemma~\ref{lem:integral}).

If $s\ge\pi/3$, we cut the circle at the largest gap, centre the coordinates at a median and use the signed displacements as weights. After subtracting a multiple of $|\sum_je^{3\ii x_j/2}|^2$, the resulting inequality is proved for sets of nine points (Proposition~\ref{prop:nine}) by comparison with the chain of step $a=2\arctan\frac14$, and propagated to all $N$ by averaging over subsets.

For Theorem~\ref{thm:C} we project the satellites radially onto the circle. The nine-point inequality excludes a large angular gap. For small gaps the radial and tangential equations together control the error in the quadratic form caused by projection. Theorem~\ref{thm:D} rests on a weighted cutting lemma (Lemma~\ref{lem:cut}) that bounds the attraction across a suitably placed cut. For Theorem~\ref{thm:E} we group the satellites by their limits. Within a group of $m$ satellites the radial equations become, on the scale $\eps^{1/3}$, the equation for a critical point of $\mathcal E_m$. The configurations of~(ii) are local minimisers of a potential among configurations symmetric under complex conjugation.

\subsection{Organisation}
Section~\ref{sec:equations} derives the limiting equations and records the regular solutions. Section~\ref{sec:kernel} collects properties of $K$. Section~\ref{sec:A} reduces Theorem~\ref{thm:A} to Propositions~\ref{prop:small} and~\ref{prop:nine}; the first is proved in Sections~\ref{sec:profile} and~\ref{sec:sine}, the second in Sections~\ref{sec:ref} and~\ref{sec:nine}, with the sign of the fifth derivative of the function $H$ of Section~\ref{sec:A} proved in Appendix~\ref{app:fifth}. Appendix~\ref{app:enclose} collects the reference values used in the nine-point argument. Section~\ref{sec:positive} proves Theorems~\ref{thm:C}, \ref{thm:D} and~\ref{thm:B}, and Section~\ref{sec:closest} proves Theorem~\ref{thm:E}. Section~\ref{sec:formal} describes a formalization of these results.

\subsection*{Notation}
For numbers $c_0,\dots,c_{N-1}$ indexed by the satellites, $\avg{c_i}=\frac1N\sum_i c_i$. For a $2\pi$-periodic function $Y$, $\overline{Y}=\frac1{2\pi}\int_0^{2\pi}Y$. For $x,y\in\mathbb R^2$, $x\cdot y$ is the scalar product and $x\wedge y=x_1y_2-x_2y_1$.

\section{The equations of motion and their limit}\label{sec:equations}

Let $D(x)=x/|x|^3$ for $x\in\mathbb R^2\setminus\{0\}$. For satellite positions $q=(q_1,\dots,q_N)$, pairwise distinct and different from $0$, let
\[
 I_i(q)=\sum_{j\ne i}D(q_j-q_i),\qquad \bar q=\frac{\eps\sum_j q_j}{1+N\eps}.
\]
The point $\bar q$ is the centre of mass of the system. The configuration is central if there is $\lambda\in\mathbb R$ such that the acceleration of each body equals $-\lambda$ times its position relative to $\bar q$. For the satellites this reads
\begin{equation}\label{eq:newton}
 D(q_i)=\lambda(q_i-\bar q)+\eps I_i(q)\qquad(1\le i\le N).
\end{equation}
The equation of the primary, $\eps\sum_i D(q_i)=\lambda\bar q$, follows from~\eqref{eq:newton}: multiply~\eqref{eq:newton} by $\eps$ and sum over $i$, using $\sum_i I_i(q)=0$ and $\eps\sum_i(q_i-\bar q)=\bar q$. We call $\lambda$ the multiplier of the configuration. Taking the wedge product of~\eqref{eq:newton} with $q_i$ and using $q_i\wedge D(q_i)=0$ gives, after division by $\eps$,
\begin{equation}\label{eq:wedge}
 q_i\wedge I_i(q)=\hl\, q_i\wedge\sum_j q_j,\qquad \hl=\frac{\lambda}{1+N\eps}.
\end{equation}

\begin{proposition}\label{prop:limit}
Under the assumptions of Theorem~\ref{thm:B} (for any $N\ge 2$), the multipliers satisfy $\lambda_n\to1$, every $p_i$ lies on the unit circle, and writing $p_i=e^{\ii\theta_i}$, the tangential forces~\eqref{eq:F} of the points $p_1,\dots,p_N$ vanish.
\end{proposition}

\begin{proof}
Since the $p_i$ are distinct, $I_i(q^{(n)})\to I_i(p)$, and $\bar q^{(n)}\to0$. Choose $i$ with $|p_i|=1$ and take the scalar product of~\eqref{eq:newton} with $q^{(n)}_i$:
\[
 |q^{(n)}_i|^{-1}=\lambda_n\big(|q^{(n)}_i|^2-q^{(n)}_i\cdot\bar q^{(n)}\big)+\eps_n\, q^{(n)}_i\cdot I_i(q^{(n)}).
\]
The left side and the bracket tend to $1$ and the last term tends to $0$, hence $\lambda_n\to1$. For an arbitrary $i$, take norms in~\eqref{eq:newton} and multiply by $|q_i^{(n)}|^2$:
\[
 1=|q_i^{(n)}|^2\,\big|\lambda_n(q^{(n)}_i-\bar q^{(n)})+\eps_n I_i(q^{(n)})\big|\longrightarrow |p_i|^3 .
\]
Hence $|p_i|=1$ for all $i$. Passing to the limit in~\eqref{eq:wedge}, with $\hl_n=\lambda_n/(1+N\eps_n)\to1$, gives $p_i\wedge I_i(p)=p_i\wedge\sum_jp_j$. For $j\ne i$ let $d_{ij}\in(0,2\pi)$ be the representative of $\theta_j-\theta_i$. Then $p_i\wedge p_j=\sin d_{ij}$ and $|p_j-p_i|=2\sin(d_{ij}/2)$, so
\[
 p_i\wedge D(p_j-p_i)=\frac{\sin d_{ij}}{8\sin^3(d_{ij}/2)}=\frac{\cos(d_{ij}/2)}{4\sin^2(d_{ij}/2)}=K(d_{ij}).
\]
Since $p_i\wedge p_i=0$, the limit equation is $\sum_{j\ne i}\big(K(d_{ij})-\sin d_{ij}\big)=0$, that is, $F_i=0$.
\end{proof}

\begin{proposition}\label{prop:regular}
Let $N\ge2$, $\eps>0$ and $q_j=e^{2\pi\ii j/N}$. Then $\bar q=0$ and $I_j(q)=-\Omega_N q_j$ with $\Omega_N>0$, and $q$ is a central configuration with multiplier $\lambda=1+\eps\Omega_N$.
\end{proposition}

\begin{proof}
The rotation by $2\pi/N$ permutes the satellites cyclically, so $\sum_j q_j=0$ and $I_{j+1}(q)=e^{2\pi\ii/N}I_j(q)$. The reflection in the line through $0$ and $q_j$ preserves the configuration and fixes $q_j$, so $I_j(q)$ is parallel to $q_j$; and $q_j\cdot I_j(q)=\sum_{k\ne j}(q_j\cdot q_k-1)/|q_k-q_j|^3<0$. Thus $I_j(q)=-\Omega_N q_j$ with $\Omega_N>0$ independent of $j$, and $D(q_j)=q_j=\lambda q_j+\eps I_j(q)$ for $\lambda=1+\eps\Omega_N$.
\end{proof}

\section{The kernel}\label{sec:kernel}

Let $G=-K'$ on $(0,2\pi)$. Write $\sh=\sin(d/2)$, $\ch=\cos(d/2)$. Differentiating~\eqref{eq:fK} with $\sh'=\ch/2$ and $\ch'=-\sh/2$ gives
\begin{equation}\label{eq:Kder}
 K'=-\frac{1+\ch^2}{8\sh^3},\qquad K''=\frac{\ch(5+\ch^2)}{16\sh^4},\qquad K'''=-\frac{5+18\ch^2+\ch^4}{32\sh^5}.
\end{equation}

\begin{lemma}\label{lem:G}
Let $0<d<2\pi$ and $u=1/\sin(d/2)\ge1$. Then
\[
 G(d)=\frac{2u^3-u}8,\qquad G''(d)=\frac{24u^5-20u^3+u}{32}\ge\frac5{32}.
\]
Hence $G$ is strictly convex, $G(2\pi-d)=G(d)$, $G$ decreases on $(0,\pi]$ and increases on $[\pi,2\pi)$, and $G\ge G(\pi)=1/8$. In particular $K$ is strictly decreasing on $(0,2\pi)$. Moreover $K(2\pi-d)=-K(d)$ and $f(2\pi-d)=-f(d)$.
\end{lemma}

\begin{proof}
By~\eqref{eq:Kder}, $G=(2-\sh^2)/(8\sh^3)$ and $G''=-K'''=(24-20\sh^2+\sh^4)/(32\sh^5)$, which are the stated expressions. The polynomial $24u^5-20u^3+u$ has derivative $120u^4-60u^2+1>0$ for $u\ge1$, and equals $5$ at $u=1$. The function $u$ is symmetric about $d=\pi$, decreases on $(0,\pi]$ and equals $1$ at $d=\pi$, while $u\mapsto(2u^3-u)/8$ is increasing for $u\ge1$ (its derivative is $(6u^2-1)/8>0$); the remaining statements follow; the last two come from $\sin((2\pi-d)/2)=\sin(d/2)$, $\cos((2\pi-d)/2)=-\cos(d/2)$ and $\sin(2\pi-d)=-\sin d$.
\end{proof}

\begin{lemma}\label{lem:series}
For $d\in\mathbb R\setminus2\pi\mathbb Z$,
\begin{equation}\label{eq:series}
 \frac{\cos(d/2)}{4\sin^2(d/2)}=\sum_{j\in\mathbb Z}\frac{(-1)^j}{(d+2\pi j)^2}.
\end{equation}
The series and the series of its termwise derivatives of every order converge absolutely and uniformly on compact subsets of $\mathbb R\setminus 2\pi\mathbb Z$; hence every derivative of $K$, and of $d\mapsto dK(d)$, may be computed termwise.
\end{lemma}

\begin{proof}
Let $m=2k+1$ be odd. From $\zeta^m-1=\prod_{j=0}^{m-1}(\zeta-e^{2\pi\ii j/m})$ with $\zeta=e^{2\ii y}$ and $|e^{2\ii x}-e^{2\ii x'}|=2|\sin(x-x')|$ we get $|\sin(my)|=2^{m-1}\prod_{j=0}^{m-1}|\sin(y-j\pi/m)|$. Because $|\sin|$ has period $\pi$, the shifts $-j\pi/m$, $0\le j<m$, may be replaced by $j\pi/m$, $|j|\le k$. Away from the zeros, take logarithms and differentiate twice in $y$; since $(\log|\sin w|)''=-1/\sin^2w$,
\[
 \frac{m^2}{\sin^2(my)}=\sum_{j=-k}^{k}\frac1{\sin^2(y+j\pi/m)} .
\]
With $y=d/(2m)$ this becomes, for $\mathcal S(d)=1/(4\sin^2(d/2))$,
\begin{equation}\label{eq:finiteS}
 \mathcal S(d)=\sum_{j=-k}^k\frac1{\big(2m\sin\frac{d+2\pi j}{2m}\big)^2}.
\end{equation}
Fix $d\notin2\pi\mathbb Z$. As $k\to\infty$ each term tends to $(d+2\pi j)^{-2}$, because $2m\sin(w/(2m))\to w$. For $|j|\le k$ we have $|d+2\pi j|/(2m)\le(|d|+2\pi k)/(4k+2)$, which is at most $2\pi/3$ once $k$ is large. Since $\sin w/w$ decreases on $(0,\pi]$, $|\sin w|\ge\frac{3\sqrt3}{4\pi}|w|$ for $|w|\le2\pi/3$, so every term of~\eqref{eq:finiteS} is at most $\big(\frac{4\pi}{3\sqrt3}\big)^2(d+2\pi j)^{-2}$, which is summable over $j\in\mathbb Z$. By dominated convergence for series, $\mathcal S(d)=\sum_{j\in\mathbb Z}(d+2\pi j)^{-2}$.

Next, $\sin^2(d/2)=4\sin^2(d/4)\cos^2(d/4)$ gives
\[
 \tfrac12\mathcal S(d/2)-\mathcal S(d)=\frac{2\cos^2(d/4)-1}{16\sin^2(d/4)\cos^2(d/4)}=\frac{\cos(d/2)}{4\sin^2(d/2)} .
\]
Since $\frac12\mathcal S(d/2)=\sum_j 2(d+4\pi j)^{-2}$, subtracting the absolutely convergent series for $\mathcal S(d)$ term by term leaves the coefficient $2-1=1$ on even indices and $-1$ on odd indices, which is~\eqref{eq:series}.

The $n$-th derivative of the $j$-th term is $(-1)^{j+n}(n+1)!\,(d+2\pi j)^{-n-2}$. On a compact subset of $\mathbb R\setminus2\pi\mathbb Z$ it is bounded by a constant times $(1+|j|)^{-2}$, so all differentiated series converge uniformly there, and termwise differentiation is permitted. The same holds for $dK(d)$, whose $n$-th derivative is $dK^{(n)}(d)+nK^{(n-1)}(d)$.
\end{proof}

\begin{lemma}\label{lem:Gbound}
For $0<|d|<2\pi$,
\begin{equation}\label{eq:Laurent}
 K(d)=\frac1{d^2}-\sum_{k\ge0}\kappa_kd^{2k},\qquad 0<\kappa_k\le\frac{2(2k+1)}{(2\pi)^{2k+2}},\qquad \kappa_0=\frac1{24},\quad \kappa_1=\frac7{1920},\quad \kappa_2=\frac{31}{193536}.
\end{equation}
For $0<d<2\pi$,
\begin{equation}\label{eq:Gbound}
 G(d)\ge\frac2{d^3}+P(d),\qquad P(d)=\frac{7d}{960}+\frac{31d^3}{48384}.
\end{equation}
The polynomial $P$ is increasing and convex on $[0,\infty)$.
\end{lemma}

\begin{proof}
For $0<|d|<2\pi$ group the terms $j$ and $-j$ of~\eqref{eq:series} and expand $(1\pm y)^{-2}=\sum_{n\ge0}(n+1)(\mp y)^n$ with $y=d/(2\pi j)$:
\[
 K(d)=\frac1{d^2}-\sum_{k\ge0}\kappa_kd^{2k},\qquad \kappa_k=-2(2k+1)\sum_{j\ge1}\frac{(-1)^j}{(2\pi j)^{2k+2}} .
\]
The double series converges absolutely for $|d|<2\pi$, so the rearrangement is valid. The inner sum is an alternating series whose terms decrease in absolute value and whose first term is negative; hence $0<\kappa_k\le2(2k+1)/(2\pi)^{2k+2}$. The $\kappa_k$ are the coefficients of the Laurent expansion of $K$ at $0$; comparing coefficients in $\cos(d/2)=2(1-\cos d)K(d)$ gives $\kappa_0,\kappa_1,\kappa_2$. Differentiating the power series termwise, $G(d)=2d^{-3}+\sum_{k\ge1}2k\kappa_kd^{2k-1}$; for $d>0$ every term of the sum is positive, and keeping $k=1,2$ gives~\eqref{eq:Gbound}.
\end{proof}

\section{\texorpdfstring{Two weighted sums and the proof of Theorem~\ref{thm:A}}{Two weighted sums and the proof of Theorem A}}\label{sec:A}

Let $N\ge9$ and fix $N$ distinct points of the unit circle with angles $\theta_i$ as in the introduction. Since $f(2\pi-d)=-f(d)$ and $d_{ji}=2\pi-d_{ij}$, for all real weights $c_0,\dots,c_{N-1}$
\begin{equation}\label{eq:weights}
 \sum_i c_iF_i=\sum_{i<j}(c_i-c_j)f(d_{ij}).
\end{equation}

\subsection{Displacements}
Let $\varphi=\avg{\theta_i-ih}$ and
\[
 z_i=\theta_i-ih-\varphi,\qquad V=\avg{z_i^2},\qquad v=1-\frac9N .
\]
Then $\avg{z_i}=0$, $z_{i+N}=z_i$ and $0\le v<1$. Rotating all points changes neither the $F_i$ nor the $z_i$; we rotate so that $\avg{e^{\ii\theta_i}}=r\ge0$ is real, and we set $\Gamma=-\avg{z_i\sin\theta_i}$. For $1\le\ell\le N-1$ the pairs $(i,i+\ell)$ form the \emph{layer}~$\ell$; put $\alpha_\ell=\ell h$ and $d_{\ell,i}=\theta_{i+\ell}-\theta_i=\alpha_\ell+z_{i+\ell}-z_i$. Let $w_\ell=\frac12$ if $2\ell=N$ and $w_\ell=1$ otherwise, and
\begin{equation}\label{eq:W}
 W=\frac1{N^2}\sum_{\ell=1}^{\lfloor N/2\rfloor}w_\ell\sum_{i=0}^{N-1}(d_{\ell,i}-\alpha_\ell)\big[K(\alpha_\ell)-K(d_{\ell,i})\big].
\end{equation}
Since $K$ is decreasing, every summand of $W$ is non-negative.

\begin{lemma}\label{lem:WrB}
$\displaystyle\frac1{N^2}\sum_i z_iF_i=W-r\Gamma$.
\end{lemma}

\begin{proof}
For the sine part,
\[
 \sum_{j}\sin(\theta_j-\theta_i)=\operatorname{Im}\Big(e^{-\ii\theta_i}\sum_je^{\ii\theta_j}\Big)=-Nr\sin\theta_i,
\]
so $-\sum_iz_i\sum_{j\ne i}\sin d_{ij}=Nr\sum_iz_i\sin\theta_i=-N^2r\Gamma$. For the part with $K$, write
\[
 \sum_iz_i\sum_{j\ne i}K(d_{ij})=\sum_{\ell=1}^{N-1}\sum_iz_iK(d_{\ell,i}).
\]
Since $d_{N-\ell,i}=2\pi-d_{\ell,i-\ell}$ and $K(2\pi-d)=-K(d)$, the layers $\ell$ and $N-\ell$ together contribute $\sum_i(z_i-z_{i+\ell})K(d_{\ell,i})=-\sum_i(d_{\ell,i}-\alpha_\ell)K(d_{\ell,i})$; when $2\ell=N$ the layer is its own partner and contributes half of this. Finally add $\sum_i(d_{\ell,i}-\alpha_\ell)K(\alpha_\ell)=0$.
\end{proof}

To compare the two terms we will use the same quadratic function of $v$ in both estimates. Set
\begin{equation}\label{eq:comparison}
 c(v)=\frac12+\frac{1+v+v^2}{50},\qquad
 \eta(v)=\frac1{170}+\frac{7v}{200}.
\end{equation}
Only the difference $\eta(v)$ enters Theorem~\ref{thm:A}. The curvature of $c$ lets us interpolate in $v$ in the Fourier estimate of Section~\ref{sec:profile}, while the three terms of $1+v+v^2$ will bound the centre-of-mass correction in Section~\ref{sec:sine}.

\begin{proposition}\label{prop:small}
If $s\le\pi/3$, then
\[
 W\ge\big(c(v)+\eta(v)\big)V,\qquad r\Gamma\le c(v)V .
\]
\end{proposition}

\begin{corollary}\label{cor:small}
If $s\le\pi/3$, then $W-r\Gamma\ge\eta(v)V$, $W\ge V/2$ and $r\Gamma\le14V/25$.
\end{corollary}

\begin{proof}
Subtract the two estimates and use $1/2<c(v)\le c(1)=14/25$.
\end{proof}

\subsection{Large gaps}\label{ssec:large}
If $s\ge\pi/3$, relabel the points cyclically so that the largest gap lies between $\theta_{N-1}$ and $\theta_0+2\pi$, and put $x_i=\theta_i-\theta_0$. Then $0=x_0<x_1<\dots<x_{N-1}=2\pi-s\le R$, where $R=\frac{5\pi}3$, and for $i<j$ the representative $d_{ij}$ equals $x_j-x_i$.

For a finite set $X\subset\mathbb R$ of $n\ge2$ points with span $L(X)=\max X-\min X<2\pi$, let $m(X)$ be a median and
\[
 M(X)=\sum_{x\in X}|x-m(X)|,\qquad S(X)=\sum_{\{x,x'\}\subset X,\ x<x'}J(x'-x),\qquad J(d)=d f(d).
\]
$M(X)$ does not depend on the choice of the median. For the set $X$ of the $x_i$, the weights $c_i=m(X)-x_i$ in~\eqref{eq:weights} give
\begin{equation}\label{eq:largeweights}
 S(X)=\sum_i(m(X)-x_i)F_i\le E\,M(X).
\end{equation}
Let $\omega=3/2$,
\[
 H(x)=J(x)-\frac65\cos(\omega x)\qquad(0<x<2\pi),\qquad U(X)=\sum_{\{x,x'\}\subset X,\ x<x'}H(x'-x)-\frac{3n}5 .
\]

\begin{lemma}\label{lem:SU}
$S(X)-U(X)=\frac35\big|\sum_{x\in X}e^{\ii\omega x}\big|^2\ge0$.
\end{lemma}

\begin{proof}
$\sum_{x<x'}2\cos(\omega(x'-x))=\big|\sum_xe^{\ii\omega x}\big|^2-n$.
\end{proof}

\begin{proposition}[Nine-point inequality]\label{prop:nine}
Let $X$ consist of nine real numbers, with span $L=L(X)\le R$ and $M=M(X)$. Then
\[
 U(X)>\frac M{72},\qquad 84\,U(X)>\Big(\frac{16\pi}9-L\Big)M .
\]
\end{proposition}

Proposition~\ref{prop:nine} is proved in Sections~\ref{sec:ref} and~\ref{sec:nine}.

\begin{lemma}\label{lem:subsets}
For $n\ge9$ and $L=L(X)\le R$ put
\[
 q_n(L)=\max\left\{\frac n{648},\,\frac{2\pi(1-1/n)-L}{84}\right\}.
\]
Then $U(X)>q_n(L)M(X)$.
\end{lemma}
\begin{proof}
Let $Y$ be a nine-element subset of $X$ chosen uniformly at random and $C=n(n-1)/72$. Each pair survives with probability $1/C$. The definition of $U$ therefore gives
\[
 U(X)=C\,\mathbb E U(Y)+\frac3{40}n(n-9),\qquad C\,\mathbb E M(Y)\ge M(X).
\]
For the inequality, pair the two extreme points of $X$, then the next two, and so on. Their lengths sum to $M(X)$ since each interval contains a median. The surviving pairs in $Y$ are disjoint, so their lengths sum to at most $M(Y)$ by the triangle inequality at its median. Now take expectations.

By Proposition~\ref{prop:nine}, $U(Y)>q_9(L(Y))M(Y)\ge q_9(L)M(Y)$. Each entry of the maximum increases by at most $(n-9)/648$ from $9$ to $n$, since $2\pi/(84\cdot 9n)<1/648$. Taking the midpoint gives $M(X)\le nL/2<3n$, so
\[
 [q_n(L)-q_9(L)]M(X)\le3n(n-9)/648\le3n(n-9)/40 ,
\]
which proves the result.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:A}}{Proof of Theorem A}}
The mean gap is $h$, so $s\ge h$.

\emph{Small gaps.} Let $s\le\pi/3$. By Lemma~\ref{lem:WrB}, Corollary~\ref{cor:small} and the Cauchy--Schwarz inequality,
\[
 \eta(v)V\le\frac1{N^2}\sum_iz_iF_i\le\frac{E}{N^2}\sum_i|z_i|\le\frac EN\sqrt V .
\]
Dividing by $\sqrt V$ if $V>0$ (if $V=0$ there is nothing to prove) and using $Nv=N-9$, we get
\begin{equation}\label{eq:rms}
 \sqrt V\le\frac E{N/170+7(N-9)/200}\le\frac{170E}N .
\end{equation}
Moreover $\theta_{i+1}-\theta_i-h=z_{i+1}-z_i\le\sqrt{2(z_i^2+z_{i+1}^2)}\le\sqrt{2NV}$, whence $s-h\le\sqrt{2NV}\le170\sqrt{2/N}\,E\le\frac{170\sqrt2}3E$. Since $170\sqrt2/3<84$, this is less than $84E$ when $E>0$.

\emph{Large gaps.} Let $s\ge\pi/3$ and cut as in Section~\ref{ssec:large}. With $L=2\pi-s$,~\eqref{eq:largeweights} and Lemmas~\ref{lem:SU} and~\ref{lem:subsets} give $E M(X)\ge S(X)\ge U(X)>q_N(L)M(X)$. As $M(X)>0$, we have $E>N/648$ and $84E>2\pi-h-L=s-h$.

\emph{Conclusion.} In all cases $0\le s-h\le84E$, and $s-h<84E$ if $E>0$. If $s\ge\pi/3$ we have shown $E/N>1/648$; so $E/N\le1/648$ implies $s<\pi/3$ and~\eqref{eq:rms}. Since $\varphi$ minimises $\varphi'\mapsto\avg{(\theta_i-ih-\varphi')^2}$, the left side of the second inequality of Theorem~\ref{thm:A} equals $\sqrt V$. \qed

\section{Small gaps: the repulsive part}\label{sec:profile}

In Sections~\ref{sec:profile} and~\ref{sec:sine} we assume $N\ge9$ and $s\le\pi/3$, and use the notation of Section~\ref{sec:A}. We also put $T_N=\frac N6-1$ and $\vk=1-\frac6N=\frac{1+2v}3$. This section proves the first inequality of Proposition~\ref{prop:small}.

\subsection{Profiles}
Fix a layer $1\le\ell\le\lfloor N/2\rfloor$. Its \emph{relative slopes} and \emph{block averages} are
\[
 y_{\ell,i}=\frac{d_{\ell,i}-\alpha_\ell}{\alpha_\ell},\qquad \bar z_{\ell,i}=\frac1\ell\sum_{j=0}^{\ell-1}z_{i+j}.
\]
Then $\bar z_{\ell,i+1}-\bar z_{\ell,i}=(z_{i+\ell}-z_i)/\ell=hy_{\ell,i}$. The \emph{profile} of the layer is the continuous function $Y_\ell$ which equals $\bar z_{\ell,i}$ at $ih$ for all $i\in\mathbb Z$ and is affine on each interval $[ih,(i+1)h]$; its slope there is $y_{\ell,i}$. Since $\bar z_{\ell,i+N}=\bar z_{\ell,i}$ and $Nh=2\pi$, $Y_\ell$ has period $2\pi$. Since $\avg{z_i}=0$, $\overline{Y_\ell}=\avg{\bar z_{\ell,i}}=0$. Since $0<d_{\ell,i}\le\ell s\le\ell\pi/3=\alpha_\ell N/6$, every slope satisfies $-1<y_{\ell,i}\le T_N$. An interval $[ih,(i+1)h]$ on which the slope is positive (negative) is called an \emph{ascending} (\emph{descending}) piece of the profile.

For $0<\alpha\le\pi$ and $-1<y$ with $\alpha(1+y)<2\pi$ let
\[
 \cD_\alpha(y)=\alpha^2y\big[K(\alpha)-K(\alpha(1+y))\big].
\]
By~\eqref{eq:W} and $\alpha_\ell=2\pi\ell/N$,
\begin{equation}\label{eq:Wlayers}
 2\pi W=\sum_{\ell=1}^{\lfloor N/2\rfloor}\frac{w_\ell}{\ell}\avg{\cD_{\alpha_\ell}(y_{\ell,i})}.
\end{equation}

\begin{lemma}[Profile lemma]\label{lem:profile}
Let $0<\alpha\le\pi$, $\beta\in\mathbb R$ and $c>0$. Assume that for all $t\in(0,T_N]$ and $\tau\in(0,1)$ with $\alpha(1+t)<2\pi$,
\begin{equation}\label{eq:six}
 \frac{\alpha^2\big[K(\alpha(1-\tau))-K(\alpha(1+t))\big]}{t+\tau}\ \ge\ \beta+c\,\frac{4t\tau}{(t+\tau)^2}.
\end{equation}
Let $Y$ be a continuous function with $\overline Y=0$ which is periodic with period $2\pi=Nh$, where $h=2\pi/N$, and which is affine on each interval $[ih,(i+1)h]$, $0\le i<N$, with slope $y_i\in(-1,T_N]$, $\alpha(1+y_i)<2\pi$. Then
\[
 \avg{\cD_\alpha(y_i)}\ge\beta\avg{y_i^2}+c\,\overline{Y^2}.
\]
\end{lemma}

\begin{proof}
Let $\Phi(y)=\cD_\alpha(y)-\beta y^2$. Dividing out, \eqref{eq:six} is equivalent to
\begin{equation}\label{eq:sixPhi}
 \frac{\Phi(t)}t+\frac{\Phi(-\tau)}\tau\ge\frac{4ct\tau}{t+\tau}.
\end{equation}
Since $\Phi(-\tau)/\tau=\alpha^2[K(\alpha(1-\tau))-K(\alpha)]-\beta\tau\to0$ as $\tau\to0^+$, letting $\tau\to0^+$ in~\eqref{eq:sixPhi} gives $\Phi(t)\ge0$; similarly $t\to0^+$ gives $\Phi(-\tau)\ge0$. Hence $\Phi(y_i)\ge0$ for all $i$.

If $Y$ is constant, then $Y=0$, all $y_i=0$, and both sides vanish. Otherwise write $\max Y=\mu_0+\varrho$ and $\min Y=\mu_0-\varrho$ with $\varrho>0$, and consider
\[
 \mathcal J=\int_0^{2\pi}\Big(\Phi(Y'(x))+c\big[\varrho^2-(Y(x)-\mu_0)^2\big]\Big)\dd x ,
\]
where $Y'$ is the slope on each piece. On a piece of slope $y\neq0$ we change variables to the height $\mu_0+\zeta$ of the graph; the integrand becomes $\big(\Phi(y)+c(\varrho^2-\zeta^2)\big)/|y|$ per unit height. Pieces of slope $0$ contribute non-negatively, and so does every piece, because $\Phi\ge0$ and $|\zeta|\le \varrho$. Let $-\varrho<\zeta<\varrho$ be such that $\mu_0+\zeta$ is not a value of $Y$ at a vertex $ih$. Following $Y$ from a point where it attains its maximum to the next point where it attains its minimum, and then back to the maximum, shows that the level $\mu_0+\zeta$ is crossed by at least one ascending piece, of slope $t>0$ say, and at least one descending piece, of slope $-\tau<0$ (Figure~\ref{fig:profile}). Their contribution at this height is at least, by~\eqref{eq:sixPhi} and the inequality of arithmetic and geometric means,
\[
 c\Big[\frac{4t\tau}{t+\tau}+(\varrho^2-\zeta^2)\Big(\frac1t+\frac1\tau\Big)\Big]\ge 4c\sqrt{\varrho^2-\zeta^2}.
\]
Integrating over $\zeta\in(-\varrho,\varrho)$, we get $\mathcal J\ge4c\cdot\frac\pi2\varrho^2=2\pi c\varrho^2$. On the other hand, the $N$ pieces of length $h$ make up exactly one period, so $\frac1{2\pi}\int_0^{2\pi}\Phi(Y')=\frac{h}{2\pi}\sum_i\Phi(y_i)=\avg{\Phi(y_i)}$. Dividing $\mathcal J\ge2\pi c\varrho^2$ by $2\pi$ gives
\[
 \avg{\Phi(y_i)}+c\varrho^2-c\,\overline{(Y-\mu_0)^2}\ge c\varrho^2 .
\]
Since $\overline Y=0$, $\overline{(Y-\mu_0)^2}=\overline{Y^2}+\mu_0^2\ge\overline{Y^2}$, and $\avg{\Phi(y_i)}=\avg{\cD_\alpha(y_i)}-\beta\avg{y_i^2}$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.9cm]
\draw[gray!60] (0,0)--(12,0) node[right,black]{\small $\mu_0-\varrho$};
\draw[gray!60] (0,2)--(12,2) node[right,black]{\small $\mu_0+\varrho$};
\draw[gray!60,dashed] (0,1.05)--(12,1.05) node[right,black]{\small $\mu_0+\zeta$};
\draw[thick] (0,0.35)--(1,0)--(2,0.8)--(3,1.6)--(4,2)--(5,1.5)--(6,0.6)--(7,0.15)--(8,0.9)--(9,1.55)--(10,1.3)--(11,0.6)--(12,0.35);
\foreach \x/\y in {0/0.35,1/0,2/0.8,3/1.6,4/2,5/1.5,6/0.6,7/0.15,8/0.9,9/1.55,10/1.3,11/0.6,12/0.35} \fill (\x,\y) circle (1.6pt);
\draw[line width=2.2pt,gray] (2,0.8)--(3,1.6);
\draw[line width=2.2pt,gray] (5,1.5)--(6,0.6);
\node at (2.25,1.45) {\small $t$};
\node at (5.85,1.35) {\small $-\tau$};
\end{tikzpicture}
\caption{A profile. Each level $\mu_0+\zeta$ strictly between the extreme values is crossed by an ascending piece (slope $t>0$) and a descending piece (slope $-\tau<0$); Lemma~\ref{lem:profile} pairs them.}
\label{fig:profile}
\end{figure}

\subsection{The first three layers}
Let $P$ be the polynomial of Lemma~\ref{lem:Gbound}. We choose the coefficient $B$ of the slope term proportional to $h^2$, so that $B/h^2$ is independent of $N$. For the profile term we interpolate linearly between the endpoints $N=9$ and $N\to\infty$:
\[
 B=\frac38(1-v)^2,\qquad C=\frac{27}{16}-\frac{1-v}{5}.
\]
Since $B+C$ is convex in $v$ and below $2$ at $v=0,1$, we have $B+C<2$ throughout. The next lemma verifies the two endpoint inequalities.

\begin{lemma}\label{lem:psi}
Let $C_0=\frac{119}{80}$, the value of $C$ at $v=0$. For $\nu>0$ and $-1<\chi <1$ put
\[
 \Psi_1(\nu)=1+\nu-\frac{27\nu}{4(1+\nu)^2},\qquad \Psi_0(\chi )=2-C_0+C_0\chi^2-\frac{2\chi }{3(1+\chi )}-\frac{27}{16}\cdot\frac{1+\chi }{4+2\chi }.
\]
Then $\Psi_1(\nu)\ge0$ and $\Psi_0(\chi)>0$.
\end{lemma}

\begin{proof}
First, $(1+\nu)^2\Psi_1(\nu)=(\nu-\frac12)^2(\nu+4)$. The two functions subtracted in $\Psi_0$ are concave on $(-1,1)$, so $\Psi_0''\ge2C_0$. At $\chi_0=1/5$,
\[
 \Psi_0(\chi_0)=2-\frac{24}{25}C_0-\frac19-\frac{81}{176}>\frac1{1600},
 \qquad
 |\Psi_0'(\chi_0)|=\Big|\frac{2C_0}5-\frac{25}{54}-\frac{675}{3872}\Big|<\frac1{20}.
\]
The quadratic lower bound from Taylor's formula is therefore positive, since its minimum is $\Psi_0(\chi_0)-\Psi'_0(\chi_0)^2/(4C_0)>0$.
\end{proof}

\begin{lemma}\label{lem:three}
For $1\le\ell\le3$, the hypothesis~\eqref{eq:six} of Lemma~\ref{lem:profile} holds with $(\alpha,\beta,c)=\big(\alpha_\ell,\,B+\alpha_\ell^3P(\alpha_\ell),\,C\big)$.
\end{lemma}

\begin{proof}
Let $\alpha=\alpha_\ell\le3h\le2\pi/3$, $t\in(0,T_N]$ and $\tau\in(0,1)$ with $\alpha(1+t)<2\pi$. Since $K'=-G$, the left side of~\eqref{eq:six} is $\alpha^3$ times the mean of $G$ over $[\alpha(1-\tau),\alpha(1+t)]$, whose midpoint is $\alpha(1+\frac{t-\tau}2)$. Also $4t\tau/(t+\tau)^2\le1$.

If $t\le\tau$, the midpoint lies in $(0,\alpha]$. As $G$ is convex on $(0,2\pi)$ and decreasing on $(0,\pi]$ (Lemma~\ref{lem:G}), the mean of $G$ over this interval is at least $G$ at the midpoint, hence at least $G(\alpha)$, and $\alpha^3G(\alpha)\ge2+\alpha^3P(\alpha)$ by Lemma~\ref{lem:Gbound}. As $B+C<2$, \eqref{eq:six} follows.

If $t>\tau$, the midpoint exceeds $\alpha$. By Lemma~\ref{lem:Gbound} the mean of $G$ over this interval is at least the mean of $d\mapsto2d^{-3}$ plus the mean of $P$, and the latter is at least $P(\alpha)$ because $P$ is convex and increasing. So it suffices to show
\[
 \frac{(1-\tau)^{-2}-(1+t)^{-2}}{t+\tau}\ge B+C\frac{4t\tau}{(t+\tau)^2},
\]
the left side being $\alpha^3$ times the mean of $d\mapsto2d^{-3}$ over this interval. Put
\[
 u=\frac t{1+t},\qquad \nu=\frac{\tau}{u(1-\tau)},\qquad \Xi=(1-u)(1+\nu u).
\]
Then $(1+t)^{-1}=1-u$, $(1-\tau)^{-1}=1+\nu u$ and $t+\tau=u(1+\nu)/\Xi$, so the left side equals $\Xi\,[2+(\nu-1)u]$ and $4t\tau/(t+\tau)^2=4\nu\Xi/(1+\nu)^2$. The difference of the two sides is therefore $\Xi\,\Psi(u,\nu)$ with
\[
 \Psi(u,\nu)=2+(\nu-1)u-\frac{4C\nu}{(1+\nu)^2}-\frac B\Xi .
\]
Here $0<u\le T_N/(1+T_N)=\vk$ and $\nu>0$. For fixed $\nu$, $\Psi$ is concave in $u$, because $\Xi$ is positive and concave in $u$; and $\Psi(0,\nu)\ge2-C-B>0$. It remains to show $\Psi(\vk,\nu)\ge0$.

Let $\chi =\frac{1-\nu}{1+\nu}\in(-1,1)$, so that $\frac{4\nu}{(1+\nu)^2}=1-\chi^2$. Since $1-\vk=\frac23(1-v)$,
\[
 \Psi(\vk,\nu)=2+(\nu-1)\vk-C(1-\chi^2)-\frac{9(1-v)}{16(1+\nu\vk)} .
\]
For fixed $\nu$ the first three terms are affine in $v$, and $(1-v)/(1+\nu\vk)$ is convex because $\vk=(1+2v)/3$. Thus the right side is concave in $v$. Its endpoint values are exactly $\Psi_0(\chi)$ at $v=0$ and $\Psi_1(\nu)$ at $v=1$. Lemma~\ref{lem:psi} proves the claim.
\end{proof}

\begin{lemma}\label{lem:residual}
\[
 2\pi\Big(W-\frac V8\Big)\ge\sum_{\ell=1}^3\frac1\ell\Big[C\avg{\bar z_{\ell,i}^2}+\Big(B-\frac{Ch^2}6+\alpha_\ell^3\big(P(\alpha_\ell)-\tfrac18\big)\Big)\avg{y_{\ell,i}^2}\Big].
\]
\end{lemma}

\begin{proof}
For $1\le\ell\le\lfloor N/2\rfloor$ we have $\cD_{\alpha_\ell}(y)=\alpha_\ell^2y\int_{\alpha_\ell}^{\alpha_\ell(1+y)}G\ge\alpha_\ell^3y^2/8$, by $G\ge1/8$ (Lemma~\ref{lem:G}). Further $\alpha_\ell^3y_{\ell,i}^2/\ell=h(z_{i+\ell}-z_i)^2$, and every unordered pair of indices occurs exactly once in $\sum_\ell w_\ell\sum_i$, so
\[
 \sum_{\ell=1}^{\lfloor N/2\rfloor}\frac{w_\ell}\ell\,\alpha_\ell^3\avg{y_{\ell,i}^2}=\frac hN\sum_{i<j}(z_i-z_j)^2=\frac hN\cdot N^2V=2\pi V,
\]
using $\sum_{i<j}(z_i-z_j)^2=N\sum_iz_i^2-(\sum_iz_i)^2$. With~\eqref{eq:Wlayers},
\[
 2\pi\Big(W-\frac V8\Big)=\sum_{\ell=1}^{\lfloor N/2\rfloor}\frac{w_\ell}\ell\avg{\cD_{\alpha_\ell}(y_{\ell,i})-\alpha_\ell^3y_{\ell,i}^2/8},
\]
and the terms with $\ell\ge4$ are non-negative. For $\ell\le3$ we have $w_\ell=1$, as $2\ell<9\le N$. For a linear function $g$ on $[0,1]$, $\int_0^1g^2=\frac12(g(0)^2+g(1)^2)-\frac16(g(1)-g(0))^2$; applied to each piece of $Y_\ell$ this gives $\overline{Y_\ell^2}=\avg{\bar z_{\ell,i}^2}-\frac{h^2}6\avg{y_{\ell,i}^2}$. Now Lemmas~\ref{lem:profile} and~\ref{lem:three} give $\avg{\cD_{\alpha_\ell}(y_{\ell,i})}\ge(B+\alpha_\ell^3P(\alpha_\ell))\avg{y_{\ell,i}^2}+C\,\overline{Y_\ell^2}$ for $\ell\le3$.
\end{proof}

\subsection{A Fourier bound}
For $0\le\Delta\le4$ let $\rho_1=1$, $\rho_2=4-\Delta$, $\rho_3=(3-\Delta)^2$ and $\Sigma_j=\sum_{\ell=1}^3\ell^j\rho_\ell$, so that
\[
 \Sigma_{-3}=\frac{11}6-\frac{25}{72}\Delta+\frac{\Delta^2}{27},\quad \Sigma_0=14-7\Delta+\Delta^2,\quad \Sigma_1=36-20\Delta+3\Delta^2,\quad \Sigma_3=276-170\Delta+27\Delta^2 .
\]

\begin{proof}[Proof of the first inequality of Proposition~\ref{prop:small}]
If $z=0$ there is nothing to prove. Write $z_i=\sum_k\hat z_ke^{2\pi\ii ki/N}$, the sum over the non-zero residues $k$ modulo $N$; then $V=\sum_k|\hat z_k|^2$. For the mode $e^{2\pi\ii ki/N}$ put $\Delta=|1-e^{\ii kh}|^2=4\sin^2(k\pi/N)$. The block average $\bar z_{\ell,i}$ multiplies this mode by $\frac1\ell\sum_{j<\ell}e^{\ii jkh}$, of squared modulus $\rho_\ell(\Delta)/\ell^2$, because $|1+e^{\ii kh}|^2=2+2\cos kh=4-\Delta$ and $1+e^{\ii kh}+e^{2\ii kh}=e^{\ii kh}(1+2\cos kh)$ with $1+2\cos kh=3-\Delta$. The relative slope $y_{\ell,i}$ multiplies it by $(e^{\ii\ell kh}-1)/(\ell h)$, of squared modulus $\Delta\rho_\ell(\Delta)/(\ell h)^2$. The modes $k$ and $N-k$ give the same $\Delta$, so we take $1\le k\le N/2$. By Parseval's identity, Lemma~\ref{lem:residual} and $\alpha_\ell^3/(\ell^3h^2)=h$, it suffices to prove, for each of these modes,
\begin{equation}\label{eq:mode}
 \left[C\left(1-\frac{\Delta}6\right)+\frac{B\Delta}{h^2}\right]\Sigma_{-3}
 +\Delta\sum_{\ell=1}^3\rho_\ell h\left(P(\ell h)-\tfrac18\right)
 \ \ge\ 2\pi\big(c(v)+\eta(v)-\tfrac18\big).
\end{equation}

\emph{Reduction to two cubics.} Write $h=h_0(1-v)$ with $h_0=2\pi/9$. We use the rational bounds
\[
 h_-=\frac29\frac{333}{106}<h_0<\frac29\frac{355}{113}=h_+
\]
which follow, for instance, from Lemma~\ref{lem:angles} in Appendix~\ref{app:enclose}. Since $\Sigma_j\ge0$, we may use $h_+$ in $B/h^2=3/(8h_0^2)$ and in the negative terms of the difference in~\eqref{eq:mode}. In the positive powers use $h^j\ge h_-^j(1-v)^j\ge h_-^j(1-jv)$ for $j=2,4$. Thus the difference is bounded below by
\begin{align*}
 F(\Delta,v)={}&\left[C\Big(1-\frac\Delta6\Big)+\frac{3\Delta}{8h_+^2}\right]\Sigma_{-3}
           -9h_+\big(c(v)+\eta(v)-\tfrac18\big)\\
 &+\Delta\left[-\frac{h_+}8(1-v)\Sigma_0
 +\frac{7h_-^2}{960}(1-2v)\Sigma_1+\frac{31h_-^4}{48384}(1-4v)\Sigma_3\right].
\end{align*}
All terms are affine in $v$ except $-9h_+c(v)$. Consequently $F$ is concave in $v$, with endpoint cubics $F_j(\Delta)=F(\Delta,j)$, $j=0,1$. More precisely,
\begin{equation}\label{eq:spec}
 F(\Delta,v)=(1-v)F_0(\Delta)+v F_1(\Delta)+\frac{9h_+}{50}v(1-v).
\end{equation}

\emph{Which frequencies need a further bound?} To separate the first two frequencies at $N=9$, set $a_1=47/100$, $a_2=33/20$. Then
\[
 4\sin^2(\pi/9)<a_1,\qquad 4\sin^2(2\pi/9)>a_2.
\]
Indeed both squared chords solve $\Delta(3-\Delta)^2=3$ by the triple-angle formula. They lie in $(0,1)$ and $(1,3)$ respectively. The polynomial increases on the first interval and decreases on the second, with values above $3$ at $a_1,a_2$.

For a polynomial $P$, write $[P]_j$ for its coefficient of degree $j$. Substitution in the displayed formula for $F$ gives
\[
\begin{array}{ll}
 F_1: & [F_1]_0,\ [F_1]_1,\ [F_1]_2,\ [F_1]_2+4[F_1]_3>0,\\
 F_0: & [F_0(a_1-x)]_j>0\quad(0\le j\le3),\\
      & F_0(a_2),\ F'_0(a_2),\ F_0(4)>0,\qquad [F_0]_3<0 .
\end{array}
\]
Thus $F_1>0$ on $[0,4]$ and $F_0>0$ on $[0,a_1]\cup[a_2,4]$. For the last interval, $F'_0$ is a downward-opening quadratic positive at $a_2$, so the minimum of $F_0$ on that interval is at an endpoint.

\emph{The interval between the first two squared chords.} Suppose $a_1<\Delta<a_2$. Then $k\ge2$. Since $k\pi/N\le\pi/2$ and the derivative of $4\sin^2$ is bounded by $4$,
\[
 \Delta\ge4\sin^2((1-v)h_0)>a_2-\tfrac{14}5v .
\]
For this $\Delta$ we need only check the endpoints of $[v_*,1]$, where $v_*=5(a_2-\Delta)/14$. We already know $F_1>0$. We expand near the minimum to keep the linear term small. With $x=\Delta-4/3$, write $F(\Delta,v_*)=\sum_{j=0}^4 q_j x^j$. The following three rational comparisons suffice:
\[
 q_0>\frac1{4000},\qquad |q_1|<\frac1{200},\qquad q_2-|q_3|-|q_4|>\frac1{10}.
\]
For a direct calculation set $A_j=[F_0(4/3+x)]_j$ and $D_j=[F_1(4/3+x)-F_0(4/3+x)]_j$, taking out-of-range coefficients to be zero. With $t=5(a_2-4/3)/14$, $b=5/14$, the coefficients to compare are
\[
 q_j=A_j+tD_j-bD_{j-1}+\frac{9h_+}{50}[(t-bx)(1-t+bx)]_j
\]
by~\eqref{eq:spec}. Since $|x|\le1$, the quartic exceeds $1/4000-|x|/200+x^2/10>0$. This completes the Fourier bound.
\end{proof}

\section{Small gaps: the term from the centre of mass}\label{sec:sine}

We keep the assumptions $N\ge9$, $s\le\pi/3$ and the rotation that makes $r=|\avg{e^{\ii\theta_i}}|=\avg{\cos\theta_i}$, and put $\gamma=r^2$, $\mu=\avg{\sin^2\theta_i}$. This section proves the second inequality of Proposition~\ref{prop:small}. Let $\iota$ be a uniformly distributed random index in $\{0,\dots,N-1\}$ and $\varpi$ an independent random variable, uniform on $[-h/2,h/2]$. Put
\[
 \Theta=\theta_\iota-z_\iota+\varpi=\iota h+\varphi+\varpi,\qquad Z=z_\iota,\qquad \sigma=\frac{\sin(h/2)}{h/2},\qquad \hat r=\sigma r .
\]
Modulo $2\pi$, $\Theta$ is uniformly distributed on the circle. Since $\Theta+Z=\theta_\iota+\varpi$, $\mathbb E\cos\varpi=\sigma$, $\mathbb E\sin\varpi=0$ and $\avg{\sin\theta_i}=0$,
\begin{equation}\label{eq:moments}
 \mathbb EZ^2=V,\qquad \mathbb E\cos(\Theta+Z)=\hat r,\qquad -\mathbb E\big[Z\sin(\Theta+Z)\big]=\sigma\Gamma .
\end{equation}

\subsection{An integral bound}

\begin{lemma}\label{lem:integral}
Let $p,w$ be continuous $2\pi$-periodic functions with $w>0$, and for real $x,Z$ let
\[
 \mathcal I(x,Z)=\int_0^Z\big[p(x+y)-y\,w(x+y)\big]\dd y .
\]
If $\Theta$ is uniformly distributed modulo $2\pi$ and $Z$ is any bounded random variable on the same probability space, with arbitrary dependence on $\Theta$, then
\begin{equation}\label{eq:nine}
 \mathbb E\,\mathcal I(\Theta,Z)\le\overline{\frac{p^2}{2w}} .
\end{equation}
\end{lemma}

\begin{proof}
Write $[x]_+=\max(x,0)$. For $Z\ge0$, $\mathcal I(x,Z)\le\int_0^\infty[p(x+y)-yw(x+y)]_+\dd y$. For $Z<0$, substituting $y\mapsto-y$, $\mathcal I(x,Z)=\int_0^{|Z|}[-p(x-y)-yw(x-y)]\dd y\le\int_0^\infty[-p(x-y)-yw(x-y)]_+\dd y$. Both bounds are non-negative, so their sum $\Sigma(x)$ bounds $\mathcal I(x,Z)$ for every $Z$, and $\mathbb E\,\mathcal I(\Theta,Z)\le\overline{\Sigma}$. The integrands vanish for $y>\max|p|/\min w$. For each fixed $y$ the points $x\pm y$ are uniformly distributed when $x$ is, so exchanging the integrals,
\[
 \overline\Sigma=\overline{\int_0^\infty\big([p-yw]_++[-p-yw]_+\big)\dd y}=\overline{\frac{p_+^2+p_-^2}{2w}}=\overline{\frac{p^2}{2w}},
\]
because $\int_0^\infty[\beta_0-y\beta_1]_+\dd y=\beta_0^2/(2\beta_1)$ for $\beta_0\ge0$, $\beta_1>0$.
\end{proof}

\begin{lemma}\label{lem:ten}
\begin{equation}\label{eq:ten}
 V\ge2\hat r^2,\qquad r\Gamma\le\Big(\frac1{2\sigma^2}+\frac\gamma8\Big)V .
\end{equation}
\end{lemma}

\begin{proof}
Take $p(x)=-2\hat r\sin x$. With $w=1$, $\mathcal I(x,Z)=2\hat r[\cos(x+Z)-\cos x]-Z^2/2$, so by~\eqref{eq:moments} and $\mathbb E\cos\Theta=0$, $\mathbb E\,\mathcal I(\Theta,Z)=2\hat r^2-V/2$, while $\overline{p^2/2}=\hat r^2$. This is the first inequality.

Next take $w(x)=1+\frac{\hat r^2}4+\hat r\cos x$, which is positive because $1+\frac{\hat r^2}4-\hat r=(1-\frac{\hat r}2)^2$ and $\hat r\le1$. Using $\int_0^Zy\cos(x+y)\dd y=Z\sin(x+Z)+\cos(x+Z)-\cos x$,
\begin{equation}\label{eq:Isecond}
 \mathcal I(x,Z)=\hat r\big[\cos(x+Z)-\cos x\big]-\hat rZ\sin(x+Z)-\Big(1+\frac{\hat r^2}4\Big)\frac{Z^2}2,
\end{equation}
so $\mathbb E\,\mathcal I(\Theta,Z)=\hat r^2+\hat r\sigma\Gamma-(\frac12+\frac{\hat r^2}8)V$. Let $b_0=\hat r/2$; then $w(x)=|1+b_0e^{\ii x}|^2$ and, expanding the geometric series,
\[
 \frac1{w(x)}=\frac{1+2\sum_{k\ge1}(-b_0)^k\cos kx}{1-b_0^2}.
\]
Multiplying by $\sin^2x=(1-\cos2x)/2$ and keeping the constant term, $\overline{\sin^2/w}=\frac{(1-b_0^2)/2}{1-b_0^2}=\frac12$. Hence $\overline{p^2/(2w)}=\hat r^2$, and~\eqref{eq:nine} gives $\hat r\sigma\Gamma\le(\frac12+\frac{\hat r^2}8)V$. As $\hat r\sigma=\sigma^2r$ and $\hat r^2=\sigma^2\gamma$, division by $\sigma^2$ gives the second inequality.
\end{proof}

\subsection{Covering the circle}

\begin{lemma}\label{lem:cover}
\begin{equation}\label{eq:eleven}
 \gamma\le \frac{\pi^2}{18}\vk^2-\frac{\pi}{2\sqrt3}\vk\Big(\mu-\frac12\Big).
\end{equation}
Moreover, if $r\Gamma>c_0V$ for some $c_0>0$, then $\mu>2c_0^2\sigma^2$ and $V<\mu\gamma/c_0^2$.
\end{lemma}

\begin{proof}
Let $\varpi_0$ be uniform on $[-\pi/6,\pi/6]$, independent of $\iota$, and $X_0=\theta_\iota+\varpi_0$. Since $s\le\pi/3$, every point of the circle lies within $\pi/6$ of some $\theta_i$, so the density of $X_0$ is at least $\frac1N\cdot\frac3\pi=(1-\vk)\cdot\frac1{2\pi}$ everywhere. Therefore, for every real $y$,
\[
 \mathbb E(\cos X_0-y)^2\ge(1-\vk)\,\overline{(\cos-y)^2}=(1-\vk)\Big(\frac12+y^2\Big).
\]
With $m_1=\mathbb E\cos\varpi_0=3/\pi$ and $m_2=\mathbb E\cos2\varpi_0=3\sqrt3/(2\pi)$, the left side equals $\frac12+m_2(\frac12-\mu)-2ym_1r+y^2$. Choosing $y=m_1r/\vk$ and rearranging gives $\mu\le\frac12+\vk/(2m_2)-m_1^2\gamma/(m_2\vk)$. Solving for $\gamma$ gives~\eqref{eq:eleven}.

By the Cauchy--Schwarz inequality, $\Gamma^2\le V\mu$. If $r\Gamma>c_0V$, then $r>0$, $V>0$ and $c_0^2V^2<\gamma\Gamma^2\le\gamma V\mu$, so $V<\mu\gamma/c_0^2$; combined with $V\ge2\sigma^2\gamma$ from~\eqref{eq:ten}, $\mu>2c_0^2\sigma^2$.
\end{proof}

\subsection{An odd variation}
\begin{lemma}\label{lem:improved}
Let $q=\mathbb E\sin^2\varpi$. Then
\[
 D:=\Big(\frac1{2\sigma^2}+\frac\gamma8\Big)V-r\Gamma
 \ge\gamma q\Big[\Big(2-\frac32r-\frac\gamma6\Big)(1-\mu)-\frac14-\frac23V\Big]_+ .
\]
\end{lemma}
\begin{proof}
For $\mathcal I$ in~\eqref{eq:Isecond}, $\mathbb E\mathcal I(\Theta,Z)\le\hat r^2$ for every bounded $Z$, with $\hat r^2-\mathbb E\mathcal I(\Theta,z_\iota)=\sigma^2D$. A displacement constant on each angular cell ignores the odd part of the first variation. To capture it, add $\chi=-\hat r\cos\theta_\iota\sin\varpi$ to $z_\iota$. With $A_0=1+\hat r^2/4$,
\begin{align*}
 \mathcal I_Z(x,Z)&=-A_0Z-\hat r[2\sin(x+Z)+Z\cos(x+Z)],\\
 \mathcal I_{ZZ}(x,Z)&=-A_0-3\hat r\cos(x+Z)+\hat rZ\sin(x+Z).
\end{align*}
At $x=\Theta$, $Z=z_\iota$ the part of the first line odd in $\varpi$ is $-\hat r(2\cos\theta_\iota-z_\iota\sin\theta_\iota)\sin\varpi$. Only this part contributes to
\[
 \mathbb E[\mathcal I_Z(\Theta,z_\iota)\chi]=\hat r^2 q[2(1-\mu)-\avg{z_i\sin\theta_i\cos\theta_i}].
\]
By Cauchy--Schwarz, the two trigonometric terms in $\mathcal I_{ZZ}$ sum to at least $-\hat r\sqrt{9+Z^2}\ge-3r-rZ^2/6$. On the segment from $z_\iota$ to $z_\iota+\chi$, we have $Z^2\le2z_\iota^2+2\chi^2\le2z_\iota^2+\gamma/2$ since $|\varpi|\le\pi/9<1/2$. Consequently
\[
 \mathcal I_{ZZ}\ge-1-3r-\gamma/3-z_\iota^2/3 .
\]
In the Taylor remainder use $\mathbb E\chi^2=\hat r^2 q(1-\mu)$ and $\mathbb E(z_\iota^2\chi^2)\le\hat r^2 q V$. This gives
\begin{align*}
 D&\ge\sigma^{-2}\mathbb E[\mathcal I(\Theta,z_\iota+\chi)-\mathcal I(\Theta,z_\iota)]\\
 &\ge\gamma q\left[
 \Big(\frac32-\frac32r-\frac\gamma6\Big)(1-\mu)-\avg{z_i\sin\theta_i\cos\theta_i}-\frac V6\right].
\end{align*}
The angles $\theta_i-z_i$ are equally spaced. By Taylor's formula,
\[
 0=\avg{\cos(2\theta_i-2z_i)}
 \ge 1-2\mu+4\avg{z_i\sin\theta_i\cos\theta_i}-2V .
\]
Substituting this upper bound for the mixed moment and using $D\ge0$ proves the lemma.
\end{proof}

\begin{proof}[Proof of the second bound in Proposition~\ref{prop:small}]
Suppose $r\Gamma>c(v)V$. This restricts the two moments $\mu,\gamma$ enough to estimate the gain from the odd variation.

\emph{The angular cells.} Write $u=1-v$ and $y=\pi u/9$. Since $\sigma\ge1-y^2/6$ and $q$ is the mean of $\sin^2 x$ on $[-y,y]$,
\[
 \sigma>\frac{47}{48},\qquad
 \frac1{2\sigma^2}\le\frac12+\frac{21}{1000}u^2,\qquad q\ge\frac{u^2}{26}.
\]
For the middle bound use the secant of $t\mapsto(1-\pi^2t/486)^{-2}/2$ on $[0,1]$ at $t=u^2$. For the last bound, integrate $\sin^2 x\ge x^2-x^4/3$ to get $q\ge y^2/3-y^4/15$.

\emph{The two moments.} By Lemma~\ref{lem:cover},
\[
 \frac\gamma V>\frac{c(v)^2}{\mu}\ge\frac4{15\mu},\qquad
 \mu>2\sigma^2 c(v)^2> m:=\frac12+\frac v{12}.
\]
Indeed $2(47/48)c(v)-(1+v/12)=(47v^2-53v+22)/1200>0$, so $2\sigma^2c(v)^2>\frac12\big(\frac{47}{24}c(v)\big)^2>\frac12\big(1+\frac v{12}\big)^2\ge m$. In~\eqref{eq:eleven} use $\pi^2/18<11/20$ and $\pi/(2\sqrt3)>9/10$. This gives
\begin{equation}\label{eq:gmom}
 \gamma\le g-\frac9{10}\vk(\mu-m),\qquad
 g=\frac{11}{20}\vk^2-\frac9{10}\vk(m-\tfrac12).
\end{equation}
In particular $r\le1/4+9v/20$, as is seen by comparing the coefficients of $g$ with those of the square of this expression. By convexity $g\le(1+7v)/16$ as well. Thus
\[
 2-\frac32r-\frac{\gamma}6\ge b:=\frac85-\frac45v .
\]

\emph{The gain.} Lemma~\ref{lem:improved} now implies
\[
 \frac DV\ge\frac{u^2}{26}\left\{\frac4{15}\left(\frac{b-1/4}{\mu}-b\right)-\frac23\gamma\right\}.
\]
Indeed, with $X=b(1-\mu)-\frac14$ the braces equal $\frac{4X}{15\mu}-\frac23\gamma$. If they are negative, the bound follows from $D\ge0$ (Lemma~\ref{lem:ten}). Otherwise $X>0$; Lemma~\ref{lem:improved} and $\gamma/V>4/(15\mu)$ give $D/V\ge q\{\cdots\}$, and $q\ge u^2/26$. Taking the tangent of $1/\mu$ at $3/5$ gives
\begin{align*}
 \frac{r\Gamma}V&\le\frac12+\frac\gamma8+u^2 J(\mu,\gamma),\\
 J(\mu,\gamma)&=\frac{21}{1000}+\frac1{26}\left\{\frac23\gamma-\frac4{15}
 \left[\Big(b-\frac14\Big)\Big(\frac{10}3-\frac{25}9\mu\Big)-b\right]\right\}.
\end{align*}
The upper bound increases with $\gamma$. On substituting~\eqref{eq:gmom} it is affine in $\mu$, with slope at most
\[
 u^2\left[\frac4{15}\cdot\frac{27}{20}\cdot\frac{25}{9\cdot26}
       -\frac3{10}\left(\frac18+\frac1{39}\right)\right]<0,
\]
since $\vk\ge1/3$ and $0<u\le1$. Thus it suffices to use $\mu=m$ and $\gamma=g$.

The comparison with $c(v)$ now involves only a quadratic. Substitution gives
\[
 J(m,g)=\frac{21}{1000}+\frac1{26}
       \left(-\frac{157}{675}+\frac{97}{225}v+\frac{13}{162}v^2\right).
\]
The constant term is less than $1/81$. The coefficient of $v$ is less than $1/60$ and dominates the positive coefficient of $v^2$. Since $u(1+v)\le1$, this gives $u^2J(m,g)\le u^2/81+uv/60$. Also
\[
 \frac g8=\frac{11}{1440}u^2+\frac{41}{960}uv+\frac{19}{320}v^2 .
\]
Adding the two bounds coefficient by coefficient yields
\[
 \frac{r\Gamma}V\le\frac12+\frac{u^2+3uv+3v^2}{50}
 =\frac12+\frac{1+v+v^2}{50}=c(v),
\]
a contradiction.
\end{proof}

\section{The shape of the nine-point kernel}\label{sec:ref}

We now turn to the large-gap estimate. We call a finite increasing sequence of real numbers a \emph{chain}. A pair of points in a chain at index distance $j$ will be compared with the corresponding pair in an equally spaced chain. The essential feature of $H$ is that it is convex up to a single change of curvature near the far end of the interval. Thus most pairs admit tangent bounds. The two exceptions are consecutive points, where we need to retain the singularity at zero, and the longest pairs, where concavity matters.

Use the reference step and lengths
\[
 a=2\arctan(1/4),\qquad t=8a,\qquad A=R-\pi/4=17\pi/12 .
\]
The step is close to half a radian and gives simple trigonometric data at all eight multiples. The reference span $t$ lies below the change of curvature, and $A$ lies above it. For $1\le j\le8$ put
\[
 \eta_j=H(ja),\qquad p_j=H'(ja),\qquad
 \ell_j(x)=\eta_j+(x-ja)p_j,\qquad \cR_j(x)=H(x)-\ell_j(x).
\]

\subsection{Reference values}

\begin{lemma}\label{lem:Hform}
For $0<x<2\pi$ let $\sh=\sin(x/2)$, $\ch=\cos(x/2)$ and let $\gamma_x=2\sh$ be the chord length. Then $f(x)=\ch/(4\sh^2)-2\sh\ch$,
\begin{equation}\label{eq:HP}
 H(x)=xf(x)-\frac65\ch(4\ch^2-3),\qquad H'(x)=f(x)-x\Big(\frac{1+\ch^2}{8\sh^3}+2\ch^2-1\Big)+\frac95\sh(3-4\sh^2),
\end{equation}
and
\begin{equation}\label{eq:Jchord}
 J(x)=x\cos\frac{3x}2\,\Big(\frac1{\gamma_x^2}+\frac1{1+\gamma_x}\Big).
\end{equation}
In particular $H(R)=0$.
\end{lemma}

\begin{proof}
The first two formulas follow from $\sin x=2\sh\ch$, $\cos x=2\ch^2-1$, $\cos\frac{3x}2=\ch(4\ch^2-3)$, $\sin\frac{3x}2=\sh(3-4\sh^2)$, $H'=f+xf'+\frac95\sin\frac{3x}2$ and $f'=K'-\cos$ with~\eqref{eq:Kder}. Since $\sin x=\gamma_x\,\ch$ and $\cos\frac{3x}2=\ch(1-\gamma_x^2)$,
\[
 f(x)=\frac{\sin x}{\gamma_x^3}-\sin x=\frac{\ch(1-\gamma_x^3)}{\gamma_x^2}=\cos\frac{3x}2\cdot\frac{1+\gamma_x+\gamma_x^2}{\gamma_x^2(1+\gamma_x)}=\cos\frac{3x}2\Big(\frac1{\gamma_x^2}+\frac1{1+\gamma_x}\Big).
\]
At $x=R$, $\cos\frac{3R}2=\cos\frac{5\pi}2=0$.
\end{proof}

The points of comparison in Figure~\ref{fig:shape} share a common arithmetic description. At $x=ja$ the half-angle is given by $e^{\ii x/2}=(4+\ii)^j/17^{j/2}$. Thus one calculation supplies all eight values and slopes. Appendix~\ref{app:enclose} gives the bounds used below and shows how to reproduce them.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.22cm,y=0.91cm,>=stealth,font=\small,
 declare function={
   ker(\x)=\x*(cos(deg(\x/2))/(4*sin(deg(\x/2))^2)-sin(deg(\x)))-6*cos(deg(3*\x/2))/5;
   slope(\x)=cos(deg(\x/2))/(4*sin(deg(\x/2))^2)-sin(deg(\x))-\x*((1+cos(deg(\x/2))^2)/(8*sin(deg(\x/2))^3)+cos(deg(\x)))+9*sin(deg(3*\x/2))/5;
 }]
\pgfmathsetmacro{\ra}{rad(2*atan(1/4))}
\pgfmathsetmacro{\rt}{8*\ra}
\pgfmathsetmacro{\rA}{17*pi/12}
\pgfmathsetmacro{\rR}{5*pi/3}
\pgfmathsetmacro{\ha}{ker(5*\ra)}
\pgfmathsetmacro{\htan}{ker(\rt)}
\pgfmathsetmacro{\pa}{slope(5*\ra)}
\pgfmathsetmacro{\ptan}{slope(\rt)}
\draw[gray!60,->] (0,0) -- (5.54,0) node[right,black] {$x$};
\draw[gray!60,->] (0,-0.83) -- (0,4.00);
\foreach \j in {1,...,8}{
 \draw[gray!42] (\j*\ra,-0.85) -- (\j*\ra,{ker(\j*\ra)});
 \fill (\j*\ra,{ker(\j*\ra)}) circle[radius=1.6pt]; }
\foreach \j in {2,...,7} \node[below] at (\j*\ra,-0.85) {$\j a$};
\node[below] at (\ra,-0.85) {$a$};
\node[below] at (\rt,-0.85) {$t$};
\draw[gray!70,dotted] (\rA,-0.85) node[below,black] {$A$} -- (\rA,{(\rA-\rt)*\ptan+\htan});
\draw[gray!70,dotted] (\rR,-0.85) node[below,black] {$R$} -- (\rR,{(\rR-\rt)*\ptan+\htan});
\draw[densely dashed] (0.46,{(0.46-5*\ra)*\pa+\ha}) -- (\rR,{(\rR-5*\ra)*\pa+\ha}) node[right] {$\ell_5$};
\draw[densely dashed] (3.04,{(3.04-\rt)*\ptan+\htan}) -- (\rR,{(\rR-\rt)*\ptan+\htan}) node[right] {$\ell_8$};
\draw[very thick] plot[domain=0.21:\rR,samples=145,smooth] (\x,{ker(\x)});
\node[right] at (0.25,2.40) {$H$};
\end{tikzpicture}
\caption{The eight reference distances. The tangent at $5a$ stays below $H$ all the way to $R$. The tangent at $t=8a$ already lies above $H$ at $A$.}\label{fig:shape}
\end{figure}

For derivatives, $H=xf-\frac65\cos(\omega x)$ gives
\begin{equation}\label{eq:derivs}
 H^{(k)}(x)=xf^{(k)}(x)+k f^{(k-1)}(x)-\tfrac65\omega^k\cos(\omega x+k\pi/2),\qquad k\ge1 .
\end{equation}
The first three derivatives of $K$ are given in~\eqref{eq:Kder}. One more differentiation gives
\[
 K^{(4)}=\frac{\ch(120-60\sh^2+\sh^4)}{64\sh^6}.
\]

\subsection{A single change of curvature}

We will use the following elementary form of Hermite interpolation several times.
\begin{lemma}\label{lem:hermite}
Suppose $g'''<0$ on an interval containing $y<z$, and write $L_y$ for the tangent to $g$ at $y$. For every $x\le z$ in the interval,
\begin{equation}\label{eq:hermite}
 g(x)\ge L_y(x)+\frac{g(z)-L_y(z)}{(z-y)^2}(x-y)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Taylor's formula expresses $(g(x)-L_y(x))/(x-y)^2$ as
$\int_0^1(1-s)g''(y+s(x-y))\dd s$. This decreases with $x$.
\end{proof}

\begin{lemma}\label{lem:curv}
There is a $\xi\in(t,A)$ such that $H''>0$ on $(0,\xi)$ and $H''<0$ on $(\xi,R]$. Also $H'''<0$ on $[7a,R]$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:fifth} in the appendix, $H^{(5)}<0$. We first apply Lemma~\ref{lem:hermite} to $g=H''$, with $z=t$. To obtain a positive tangent on the full interval we take the dyadic angle $y=9\pi/16$, close to the minimum of $H''$ on $(0,t]$. The required comparisons from~\eqref{eq:derivs} are
\[
 H'''(y)>0,\qquad
 H''(y)-yH'''(y)>0,\qquad H''(t)>H''(y)+(t-y)H'''(y).
\]
For instance, using $\cos y=-\sin(\pi/16)$ and halving from $\pi/4$ gives
$1/25<H''(y)<1/20$, $0<H'''(y)<1/100$, while $H''(t)>1/10$. Thus both the tangent and the quadratic correction in~\eqref{eq:hermite} are positive away from the point of contact, and $H''>0$ up to $t$.

The same derivative formulas give $H'''(7a)<0$ and $H''(A)<0$. Since $H'''$ is strictly concave and is positive at $y<7a$, it stays negative from $7a$ onwards. In particular $H''$ decreases strictly from $t$ to $R$, proving the assertion.
\end{proof}

\subsection{Bounds for non-consecutive pairs}

The long chains of Section~\ref{sec:nine} will also use a line whose slope is between the last two reference slopes. Take the secant $s_*$ through $(7a,\eta_7)$ and $(t,\eta_8)$ and shift it down just enough for the following two comparisons.
\begin{gather*}
 p_*=(\eta_8-\eta_7)/a,\qquad s_*(x)=\eta_8+(x-t)p_*,\qquad \beta_*=\cR_7(t),\\
 d_*=\max\{\beta_*/4,\,s_*(A)-H(A)\},\qquad
 \ell_*=s_*-d_*,\qquad \cR_*=H-\ell_* .
\end{gather*}
The two possible losses are the deviation from the secant between its contacts and the deficit at $A$. For the eighth tangent put
\[
 \lambda_*=\frac{\ell_8(A)-H(A)}{(A-t)^2}.
\]

\begin{lemma}\label{lem:tangents}
For $0<x\le R$ one has
\begin{equation}\label{eq:tangents}
 \begin{aligned}
  H(x)&\ge\ell_j(x) &&(2\le j\le5),\\
  H(x)&\ge\ell_j(x) &&(j=6,7,*\,,\ x\le A),\\
  H(x)&\ge\ell_8(x)-\lambda_*(x-t)^2 &&(x\le A).
 \end{aligned}
\end{equation}
On $[A,R]$ we have $\ell_*>\ell_7$ and $\cR_*$ is decreasing.
\end{lemma}
\begin{proof}
By convexity up to $\xi$, every tangent $\ell_j$ lies below $H$ there, and $p_2<\cdots<p_7<p_*<p_8$. Beyond $\xi$ the difference between $H$ and any line is concave, so it suffices to check the other endpoint. We use the following comparisons, obtained from Table~\ref{tab:ref} and~\eqref{eq:HP}:
\[
 \ell_5(R)<0=H(R),\qquad
 0<d_*<\beta_*,\qquad H'(A)<p_*,\qquad
 \lambda_*>0 .
\]
For $j\le5$ the slopes and the comparison at $5a$ give $\ell_j(R)\le\ell_5(R)$. Similarly $\ell_6(A)\le\ell_7(A)$. At $t$ the line $\ell_*$ exceeds $\ell_7$ by $\beta_*-d_*$ and has greater slope. Hence $\ell_7(A)<\ell_*(A)\le H(A)$. Also $H'$ decreases on $[A,R]$ and $H'(A)<p_*$, proving the last assertion.

To check $\ell_*$ between $7a$ and $t$, write $w=(x-7a)/a$. By Lemmas~\ref{lem:curv} and~\ref{lem:hermite} with $g=H$, $y=7a$, $z=t$,
\[
 H(x)\ge\ell_7(x)+w^2\beta_*,
 \qquad s_*(x)-H(x)\le w(1-w)\beta_*\le\beta_*/4 .
\]
For $x<7a$ compare $\ell_*$ with $\ell_7$, and from $t$ to $\xi$ compare it with $\ell_8$. Concavity completes the comparison up to $A$. Finally on $[t,A]$ use Lemma~\ref{lem:hermite} with $y=t$, $z=A$ to obtain the bound for $\ell_8$. On $(0,t]$ convexity suffices.
\end{proof}

\subsection{Consecutive pairs}
For a short distance we keep the pole of $H$. Put $Q=-p_1>0$ and $k_0=aQ-\eta_1$, so that $a^2Q/x-k_0$ has the same value and slope as $H$ at $a$.

\begin{lemma}\label{lem:recip}
For $0<x\le R$,
\begin{equation}\label{eq:recip}
 H(x)\ge\frac{a^2Q}x-k_0 .
\end{equation}
\end{lemma}
\begin{proof}
On $(0,2a]$ the Laurent expansion~\eqref{eq:Laurent} gives $(xK(x)-1/x)'''\le0$, since after the linear term all coefficients are negative. Furthermore
\[
 \left(-x\sin x-\tfrac65\cos(3x/2)\right)'''
 =3\sin x+x\cos x-\tfrac{81}{20}\sin(3x/2)<0.
\]
Indeed $x\cos x\le\sin x$ and $\sin(3x/2)\ge\sin x$ for $0<x\le2a<1$. Thus $H''(x)-2/x^3$ is decreasing. Since $a^2Q<1$, so is $H''(x)-2a^2Q/x^3$. At $2a$ this last difference is positive by~\eqref{eq:derivs}, namely $H''(2a)>Q/(4a)$. This proves that $H(x)-a^2Q/x$ is convex up to $2a$. Its derivative vanishes at $a$.

From $2a$ to $3a$, compare the reciprocal function with $\ell_2$. We have just verified the comparison at $2a$, and the reference values give
\[
 \min\{\ell_2(3a),\ell_5(3a)\}>\frac{aQ}3-k_0 .
\]
Since the reciprocal function is convex it lies below $\ell_2$ between the endpoints. Beyond $3a$ it decreases while $\ell_5$ increases. Lemma~\ref{lem:tangents} gives both line bounds.
\end{proof}

\section{Proof of the nine-point inequality}\label{sec:nine}

Throughout this section $X=\{x_0<x_1<\dots<x_8\}$; translating, we assume $x_0=0$, so $L=x_8\le R$. Let $g_i=x_i-x_{i-1}$ ($1\le i\le8$), $U=U(X)$ and $M=M(X)$. The median is $x_4$, so
\[
 M=\sum_{i=1}^8\mu_ig_i,\qquad \mu_i=\min(i,9-i),\qquad \sum_i\mu_i=20 .
\]
Write $U_a=\sum_{j=1}^8(9-j)\eta_j-27/5$ for $U$ at the reference chain $x_i=ia$. When we sum the affine bounds of the preceding section, the coefficient of a given gap depends on the number of pairs spanning it. Among $n$ consecutive gaps, the number of blocks of $k$ consecutive gaps containing the $i$-th is
\[
 \nu^{(n)}_{k,i}=\min(i,n+1-i,k,n+1-k),
\]
since a block can start at any index from $\max(1,i-k+1)$ to $\min(i,n+1-k)$.

For consecutive points the reciprocal bound~\eqref{eq:recip} combines with a linear term by completing a square. For all $g,q>0$ we have
\begin{equation}\label{eq:square}
 \frac{a^2Q}g-aQ+q(g-a)
 =\frac{(\sqrt q\,g-a\sqrt Q)^2}g-a(\sqrt q-\sqrt Q)^2 .
\end{equation}
For a given $q$, minimizing over $g$ costs exactly $a(\sqrt q-\sqrt Q)^2$ relative to setting $g=a$. This explains the choice of a reference chain. We want its nearest-neighbour slope $-Q$ to balance the combined slopes $q$ contributed by more distant pairs. We will need only the sum of these squared differences.

\subsection{Short chains}

\begin{lemma}\label{lem:short}
If $L\le A$, then $U>M/72$ and $84U>(\frac{16\pi}9-L)M$.
\end{lemma}

\begin{proof}
With $\theta=L-t$ and $w=A-t$, the estimate for the longest pair loses at most $\lambda_*\theta^2$. Apply~\eqref{eq:recip} to consecutive points and~\eqref{eq:tangents} to all remaining pairs. For each block of $k\ge2$ gaps, the tangent gives $\eta_k$ plus $p_k$ times the sum of $g_i-a$ over that block, apart from this one loss. Thus
\[
 U\ge U_a-\lambda_*\theta^2+
 \sum_{i=1}^8\Big[\frac{a^2Q}{g_i}-aQ+\Pi_i(g_i-a)\Big],
 \qquad \Pi_i=\sum_{k=2}^8\nu^{(8)}_{k,i}p_k .
\]

\emph{Keeping the span fixed.} Use the weight that occurs in the desired gap bound,
\[
 \tau(L)=\frac{16\pi/9-L}{84},\qquad \tau_t=\tau(t).
\]
Since $M=20a+\sum_i\mu_i(g_i-a)$, subtracting $\tau(L)M$ introduces the linear term $20a\theta/84$. We may subtract the same number $\beta$ from every coefficient of $g_i-a$ and add back $\beta\theta$, because $\sum_i(g_i-a)=\theta$. Taking $\beta=\theta-20a/84$ cancels the linear term and supplies $\theta^2$ to offset the loss on the longest pair. The new coefficients are
\[
 q_i(\theta)=\Pi_i-\mu_i\tau(L)-\beta
 =q_i(0)-k_i\theta,\qquad k_i=1-\mu_i/84 .
\]
They are positive, since $q_i(w)>2$ by Table~\ref{tab:ref}. Applying~\eqref{eq:square} gives
\begin{equation}\label{eq:bias}
 U-\tau(L)M\ge U_a-20a\tau_t+(1-\lambda_*)\theta^2
       -a\sum_i\big(\sqrt{q_i(\theta)}-\sqrt Q\big)^2 .
\end{equation}

\emph{Three coefficients.} Write $d_i=\sqrt{q_i(0)}$ and $b_i=\sqrt Q/d_i$. Rationalizing the difference of square roots gives the identity
\[
 \big(\sqrt{q_i(\theta)}-\sqrt Q\big)^2
 =(d_i-\sqrt Q)^2-k_i(1-b_i)\theta
 +\frac{b_i k_i^2\theta^2}{(d_i+\sqrt{q_i(\theta)})^2}.
\]
Only the last denominator varies, and it is smallest at $\theta=w$. Thus~\eqref{eq:bias} is bounded below by $C_0+C_1\theta+C_2\theta^2$, with
\begin{align*}
 C_0&=U_a-20a\tau_t-a\sum_i(d_i-\sqrt Q)^2>1/240,\\
 C_1&=a\sum_i k_i(1-b_i),\qquad -1/18<C_1<0,\\
 C_2&=1-\lambda_*-a\sum_i\frac{b_i k_i^2}{(d_i+\sqrt{q_i(w)})^2}>1/5 .
\end{align*}
Only four terms are needed in each sum, each counted twice. To compute them from Table~\ref{tab:ref}, start with $\Pi_1=\sum_{k=2}^8p_k$ and use $\Pi_i-\Pi_{i-1}=\sum_{k=i}^{9-i}p_k$ for $2\le i\le4$. Then $q_i(0)=\Pi_i-i\tau_t+20a/84$ for those four indices.

For $\theta\le0$ the lower bound is positive and $\tau(L)\ge1/72$. For $0\le\theta\le w$ it exceeds
\[
 P(\theta)=1/240-\theta/18+\theta^2/5>0
\]
by the negative discriminant. It remains to cover the part near $A$ where $\tau(L)<1/72$. There $M\le4L<18$, so it suffices to prove $P(\theta)>18(1/72-\tau(L))$. The difference decreases on $[0,w]$ because $w<2/3$. At the right endpoint $w>1/2$, so
\[
 P(w)>P(1/2)>1/40>18(1/72-\tau(A)).
\]
This gives both bounds.
\end{proof}

\subsection{Long chains}
When $L>A$, a pair distance can exceed the range of its supporting line. For an interior point $x_i$, however, its two distances to the endpoints add up to $L$. The following comparison uses the contribution of the shorter distance to control the longer one. Put
\[
 b=\pi/6,\qquad d_0=R-A=\pi/4,\qquad
 T(x)=\cR_2(x)+\cR_*(R-x)\quad(0<x\le d_0).
\]

\begin{lemma}\label{lem:T}
For $0<x\le d_0$,
\[
 T(x)>0,\qquad T(x)>2\Big(\frac34-\frac xb\Big).
\]
\end{lemma}

\begin{proof}
\emph{Curvature.} We claim $T'''<0$. By Lemma~\ref{lem:fifth}, $H^{(4)}$ decreases. Thus on $0<x\le b$ the sum
$T^{(4)}(x)=H^{(4)}(x)+H^{(4)}(R-x)$ is at least $H^{(4)}(b)+H^{(4)}(R)$, and on $b\le x\le d_0$ it is at least $H^{(4)}(d_0)+H^{(4)}(R-b)$. Both lower bounds are positive, and $H'''(d_0)<H'''(A)$, by~\eqref{eq:derivs}. These comparisons use only $b$, $d_0$, $R$ and their complements in $R$, with $R-b=3\pi/2$. Hence $T'''$ increases up to $T'''(d_0)=H'''(d_0)-H'''(A)<0$.

\emph{The constant bound.} Put $D=-(d_0-b)T'(b)$. The values and slopes from~\eqref{eq:HP} give
\[
 T(d_0)>T(b)>0,\qquad 0<D<4T(b).
\]
Here $T(b)=H(b)+H(3\pi/2)-\ell_2(b)-\ell_*(3\pi/2)$ and
$T'(b)=H'(b)-H'(3\pi/2)-p_2+p_*$. Applying Lemma~\ref{lem:hermite} with $g=T$, $y=b$, $z=d_0$ and writing $s=(x-b)/(d_0-b)$ yields
\[
 T(x)\ge T(b)-Ds+\big[T(d_0)-T(b)+D\big]s^2
 \ge T(b)-D/4>0 .
\]

\emph{The linear bound.} It remains to consider $0<x<3b/4$. Since $T'(b)<0$ and $T(d_0)>T(b)$, $T''$ is positive somewhere to the right of $b$. It is decreasing, hence positive on $(0,b]$. We use the tangent of $T$ at $z=R-10a$, the unused length when the reference span is $10a$. We have $0<z<3b/4$, and the endpoint comparisons are
\[
 T(z)-zT'(z)>3/2,\qquad T(z)+(3b/4-z)T'(z)>0 .
\]
To evaluate these, $R-z=10a$ and
\[
 e^{\ii z/2}=\frac{-\sqrt3+\ii}2\,\frac{(4-\ii)^{10}}{17^5},
 \qquad
 T'(z)=H'(z)-H'(10a)-p_2+p_* .
\]
Thus this tangent lies above the required line at both ends of $[0,3b/4]$, proving the second assertion by convexity.
\end{proof}

\begin{lemma}\label{lem:paired}
Let $j,k\in\{2,3,4,5,6,7,*\}$ and $x,y>0$ with $x+y\le R$. Then $\cR_j(x)+\cR_k(y)\ge0$. If $y>A$, then $x<d_0$ and $\cR_j(x)+\cR_k(y)\ge T(x)$.
\end{lemma}

\begin{proof}
If $x,y\le A$, the claim follows from~\eqref{eq:tangents}. Since $x+y\le R<2A$, at most one of $x,y$ exceeds $A$, and the first claim is symmetric; so let $y>A$. Then $x\le R-y<R-A=d_0<2a$. The slopes increase along $p_2,p_3,\dots,p_7,p_*$. As $p_2$ is the smallest of them and $\ell_j(2a)\le H(2a)=\ell_2(2a)$ by~\eqref{eq:tangents}, $\ell_j\le\ell_2$ on $(0,2a]$, so $\cR_j(x)\ge\cR_2(x)$. For $k\le7$, $p_k\le p_7$ and $\ell_k(7a)\le H(7a)=\ell_7(7a)$, so $\ell_k\le\ell_7$ on $[7a,\infty)$; and $\ell_7<\ell_*$ on $[A,\infty)$ (proof of Lemma~\ref{lem:tangents}). So $\ell_k\le\ell_*$ on $[A,\infty)$ for all $k$, and $\cR_k(y)\ge\cR_*(y)$. By Lemma~\ref{lem:curv}, $H''<0$ on $(\xi,R]\supset[A,R]$, so $\cR_*'=H'-p_*\le H'(A)-p_*<0$ on $[A,R]$; as $A<y\le R-x$, $\cR_*(y)\ge\cR_*(R-x)$. Hence $\cR_j(x)+\cR_k(y)\ge T(x)>0$ by Lemma~\ref{lem:T}.
\end{proof}

\begin{lemma}\label{lem:long}
If $A\le L\le R$, then $U>M/72$ and $84U>(\frac{16\pi}9-L)M$.
\end{lemma}

\begin{proof}
Let $L'=x_7-x_1$ and $e_i=x_{i+1}-x_i$ for $1\le i\le6$. Of the $36$ pairs, $21$ lie among the interior points $x_1,\dots,x_7$, $14$ consist of an endpoint and an interior point, and one is $\{x_0,x_8\}$. We bound $H$ on an interior pair spanning $k$ of the gaps $e_i$ by Lemma~\ref{lem:recip} if $k=1$, by $\ell_k$ if $2\le k\le5$, and by $\ell_7$ if $k=6$, that is, for $L'$; for $1\le i\le7$ we bound $H(x_i)$ by $\ell_{j_i}$ and $H(L-x_i)$ by $\ell_{j_{8-i}}$, where $(j_1,\dots,j_7)=(2,3,4,5,6,7,*)$; and we keep $H(L)$.

\emph{Control of the remainders.} For the interior pairs with $k\le5$ use~\eqref{eq:tangents} and~\eqref{eq:recip}. For each interior point the two endpoint remainders have non-negative sum by Lemma~\ref{lem:paired}. It remains to account for $\cR_7(L')$, which is non-negative if $L'\le A$.

If $L'>A$, write $\chi=(L'-A)/d_0$. By concavity of $\cR_7$ on $[A,R]$,
\[
 \cR_7(L')\ge(1-\chi)\cR_7(A)+\chi\cR_7(R)>-3\chi ,
\]
since $\ell_7(R)<3$ by Table~\ref{tab:ref}. Now $g_1+g_8=L-L'\le R-L'<d_0$, and the complementary distances $L-g_1,L-g_8$ both exceed $A$. Lemmas~\ref{lem:paired} and~\ref{lem:T} show that the contributions of $x_1,x_7$ against the endpoints total at least
\[
 T(g_1)+T(g_8)>3-\frac2b(g_1+g_8)\ge3\chi ,
\]
as $2/b=3/d_0$. This covers the deficit.

\emph{The linear terms.} Let $\bar p=\sum_{j=2}^7p_j+p_*$. The linear parts of the bounds for the endpoint pairs add up to a constant plus $\bar pL+\sum_{i=1}^7(p_{j_i}-p_{j_{8-i}})x_i$. The coefficients of the $x_i$ sum to zero, so substituting $x_i=x_1+\sum_{m<i}e_m$ eliminates $x_1$. Together with the interior pairs, the coefficient of $e_i$ is
\[
 q'_i=\sum_{k=2}^5\nu^{(6)}_{k,i}p_k+p_7+\sum_{m=1}^i\big(p_{j_{8-m}}-p_{j_m}\big),\qquad q'_{7-i}=q'_i ,
\]
so that $q'_1=\bar p-p_2-p_6$, $q'_2-q'_1=p_2+p_4+p_5+p_7$ and $q'_3-q'_2=p_3+p_6$.

\emph{The reference configuration.} Let $L=10a$ and $x_i=(i+1)a$ for $1\le i\le7$, so all $e_i=a$. For $2\le k\le5$, the $7-k$ interior pairs and two endpoint terms that use $\ell_k$ give $(9-k)\eta_k$, as in $U_a$. The remaining bounds give $6\eta_1+\ell_7(6a)+2\eta_6+2\eta_7+2\ell_*(8a)$, with $\ell_7(6a)=\eta_7-ap_7$ and $\ell_*(8a)=\eta_8-d_*$. At this configuration the sum of all bounds except $H(L)$, minus $\frac{27}5$, equals $U_a+\Delta_0$, where $\Delta_0=-2\eta_1-\eta_6+\eta_7+\eta_8-2d_*-ap_7$. Since the bounds depend on $L$ and the $e_i$ only through $H(L)$, $\bar pL$, the $q'_ie_i$ and the $a^2Q/e_i$, we obtain for every $X$ with $A\le L\le R$
\[
 U\ge H(L)+U_a+\Delta_0+(L-10a)\bar p+\sum_{i=1}^6\Big[\frac{a^2Q}{e_i}-aQ+q'_i(e_i-a)\Big].
\]

The seven interior points have median $x_4$. Thus $M=L+\sum_{i=1}^6\mu'_ie_i$ with $\mu'_i=\min(i,7-i)$ and $\sum_i\mu'_i=12$. Put $q_i=q'_i-\mu'_i/72$, which is positive by the above differences and Table~\ref{tab:ref}. By~\eqref{eq:square},
\begin{align*}
 U-M/72&\ge\Omega(L),\\
 \Omega(L)&=H(L)+(L-10a)\bar p+U_a+\Delta_0-\frac{L+12a}{72}
             -2a\sum_{i=1}^3(\sqrt{q_i}-\sqrt Q)^2 .
\end{align*}
All terms except $H(L)$ are affine or constant in $L$. By Lemma~\ref{lem:curv}, $\Omega$ is concave on $[A,R]$, so only its endpoint values matter. Substitution from Table~\ref{tab:ref} and~\eqref{eq:HP} gives
\[
 \Omega(A)>1/100,\qquad \Omega(R)>1/20 .
\]
Here $H(R)=0$ and $H(A)=\cos(\pi/8)\{A[\gamma_A^{-2}+(1+\gamma_A)^{-1}]-6/5\}$ with $\gamma_A^2=2+(\sqrt6-\sqrt2)/2$ by~\eqref{eq:Jchord}. This proves $U>M/72$. Finally $16\pi/9-L\le16\pi/9-A=13\pi/36<84/72$, giving the other inequality.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nine}]
Translate so that the smallest point is $0$; this changes neither $U(X)$ nor $M(X)$. Lemmas~\ref{lem:short} and~\ref{lem:long} cover $L\le A$ and $A\le L\le R$.
\end{proof}

\section{Positive masses}\label{sec:positive}

In this section we consider a single central configuration~\eqref{eq:newton} of the primary and $N\ge9$ satellites of mass $\eps>0$. Replacing $q_i$ by $q_i/R_*$ and $\lambda$ by $\lambda R_*^3$ preserves~\eqref{eq:newton} and does not change $\eps$ or $\delta$; we therefore assume $R_*=\max_i|q_i|=1$, so that $\delta=\min_{i\ne j}|q_i-q_j|$. We write
\[
 r_i=|q_i|,\qquad u_i=\frac{q_i}{r_i},\qquad l_{ij}=|q_i-q_j|,\qquad \gamma_{ij}=|u_i-u_j| .
\]

\subsection{Elementary estimates}

\begin{lemma}\label{lem:lambdapos}
$\lambda>0$. More precisely, $\lambda(1-u_k\cdot\bar q)\ge1$ for every $k$ with $r_k=1$, and $|\bar q|<1$.
\end{lemma}

\begin{proof}
Let $r_k=1$. For every $j$, $u_k\cdot(q_j-q_k)=u_k\cdot q_j-1\le r_j-1\le0$, so $u_k\cdot I_k(q)\le0$. The scalar product of~\eqref{eq:newton} with $u_k$ gives $1=\lambda(1-u_k\cdot\bar q)+\eps\,u_k\cdot I_k(q)$, hence $\lambda(1-u_k\cdot\bar q)=1-\eps\,u_k\cdot I_k(q)\ge1$. Since $|\bar q|\le N\eps/(1+N\eps)<1$, the factor $1-u_k\cdot\bar q$ is positive, and so is $\lambda$.
\end{proof}

\begin{lemma}\label{lem:packing}
$\delta\le1$ and $N\delta^2\le9$. For every $i$,
\[
 \sum_{j\ne i}l_{ij}^{-3}\le\frac{27}{\delta^3},\qquad \sum_{j\ne i}l_{ij}^{-1}\le\frac{6\sqrt N}\delta\le\frac{18}{\delta^2}.
\]
\end{lemma}

\begin{proof}
The open discs of radius $\delta/2$ about the satellites are disjoint and lie in the disc of radius $1+\delta/2$ about the origin, so $N\delta^2\le(2+\delta)^2$. As $N\ge9$, this gives $3\delta\le2+\delta$, i.e.\ $\delta\le1$, and then $N\delta^2\le9$. Fix $i$ and let $l$ be the distance from $q_i$ to its $k$-th nearest satellite. The $k+1$ discs about $q_i$ and its $k$ nearest satellites lie in the disc of radius $l+\delta/2$ about $q_i$, so $(k+1)\delta^2\le(2l+\delta)^2\le9l^2$, using $\delta\le l$. Hence $l\ge\sqrt k\,\delta/3$. For the first sum use $l\ge\delta$ for $k\le9$ and $l^{-3}\le27k^{-3/2}\delta^{-3}$ for $k\ge10$, with $\sum_{k\ge10}k^{-3/2}\le\int_9^\infty x^{-3/2}\dd x=\frac23$; this gives $(9+18)\delta^{-3}$. For the second, $\sum_{k=1}^{N-1}3k^{-1/2}\delta^{-1}\le6\sqrt N/\delta$, and $\sqrt N\le3/\delta$.
\end{proof}

\begin{lemma}\label{lem:Ddiff}
If $|p|,|p'|\ge l>0$, then $|D(p)-D(p')|\le2l^{-3}|p-p'|$.
\end{lemma}

\begin{proof}
Write $p=b\mathbf u$, $p'=b'\mathbf u'$ with unit vectors $\mathbf u,\mathbf u'$ and $b\le b'$. Then
\[
 |D(p)-D(p')|^2=(b^{-2}-b'^{-2})^2+\frac{|\mathbf u-\mathbf u'|^2}{b^2b'^2},\qquad |p-p'|^2=(b-b')^2+bb'|\mathbf u-\mathbf u'|^2 .
\]
Now $(b^{-2}-b'^{-2})^2=(b'-b)^2(b+b')^2/(b^4b'^4)\le4(b'-b)^2/(b^4b'^2)\le4l^{-6}(b-b')^2$ and $1/(b^2b'^2)\le4bb'/l^6$.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:C}}{Proof of Theorem C}}
Write $\tau=\eps/\delta^3$, the reciprocal of the ratio in Theorems~\ref{thm:C} and~\ref{thm:D}. The force between two satellites at distance $\delta$ has size $\tau\delta$, and its derivative has size at most $2\tau$. We assume $\tau\le10^{-5}$. First we show that radial projection changes the angular equations only slightly. This will exclude a large angular gap. For small gaps we will need more, namely an error that vanishes at the regular polygon.

Write $\rho=1-\min_i r_i$, $\mu=\max_i\sum_{j\ne i}l_{ij}^{-1}$ and $\hl=\lambda/(1+N\eps)$. By Lemma~\ref{lem:packing}, $N\eps\le9\tau\delta$ and $\eps\mu\le18\tau\delta$.

\emph{Step 1: the radii.} Since $u_i\cdot(q_j-q_i)=r_ju_i\cdot u_j-r_i$, $u_i\cdot u_j=1-\gamma_{ij}^2/2$ and $\lambda\,u_i\cdot\bar q=\eps\hl\,u_i\cdot\sum_jq_j$, the scalar product of~\eqref{eq:newton} with $u_i$ is
\begin{equation}\label{eq:radial}
 r_i^{-2}=\lambda r_i+\eps\,\Phi_i(r),\qquad \Phi_i(r)=\sum_{j\ne i}\frac{r_j-r_i-r_j\gamma_{ij}^2/2}{l_{ij}^3}-\hl\,u_i\cdot\sum_jq_j .
\end{equation}
We have $l_{ij}^2=(r_i-r_j)^2+r_ir_j\gamma_{ij}^2$. Let $r_k=1$. Then every term of the sum in $\Phi_k$ is non-positive, and since $r_j\gamma_{kj}^2\le l_{kj}^2$ and $1-r_j\le\rho$, the sum is at least $-27\rho\delta^{-3}-\mu/2$ by Lemma~\ref{lem:packing}. Writing $\lambda=\hl(1+N\eps)$ and $u_k\cdot\sum_jq_j=1+\sum_{j\ne k}r_ju_k\cdot u_j$, the row $k$ of~\eqref{eq:radial} becomes
\[
 1=\hl\,\Big[1+(N-1)\eps-\eps\sum_{j\ne k}r_ju_k\cdot u_j\Big]+\eps\sum_{j\ne k}\frac{r_j-1-r_j\gamma_{kj}^2/2}{l_{kj}^3},
\]
where the bracket lies in $[1,1+2N\eps]$. Thus
\[
 1-18\tau\le \frac1{1+2N\eps}\le\hl\le1+27\tau\rho+\eps\mu/2\le1+36\tau .
\]
At a smallest radius $r_m=1-\rho$, the pair sum in $\Phi_m$ is at most $27\rho/\delta^3$. Subtracting the radial equation at $k$ from the one at $m$, using $(1-\rho)^{-2}-1\ge2\rho$ and bounding the two centre-of-mass terms by $\hl N$ each, gives
\[
 (2+\lambda-54\tau)\rho\le\eps\mu/2+2\hl N\eps\le (9+18\hl)\tau\delta .
\]
Here $\lambda\ge\hl$, so the coefficient on the left exceeds $29/10$ while $9+18\hl<29$. In particular
\begin{equation}\label{eq:rho}
 \rho<10\tau\delta,\qquad 1-18\tau\le\hl\le1+36\tau .
\end{equation}

\emph{Step 2: projection.} From $l_{ij}^2\le\rho^2+\gamma_{ij}^2$ we obtain $\gamma_{ij}\ge\delta\sqrt{1-100\tau^2}$. We will use just
\begin{equation}\label{eq:twenty}
 r_i\ge9/10,\qquad \gamma_{ij}\ge9\delta/10,\qquad N\delta<7 .
\end{equation}
Indeed, the directions $u_i=e^{\ii\theta_i}$ are distinct; from now on we label the satellites $q_0,\dots,q_{N-1}$ so that $\theta_0<\dots<\theta_{N-1}<\theta_0+2\pi$, with indices modulo $N$. Moreover the $N$ successive angular gaps each exceed the corresponding chord. For a pair at cyclic index distance $k$, both arcs have length at least $9k\delta/10$. The chord is at least $2/\pi$ times the shorter arc, so $\gamma_{ij}\ge k\delta/2$. There are at most two such indices at each $k$. As $\sum_{k\ge1}k^{-2}\le2$, we get
\begin{equation}\label{eq:twentyone}
 \sum_{j\ne i}\frac1{\gamma_{ij}^2}\le\frac{16}{\delta^2},\qquad
 \sum_{j\ne i}\frac1{\gamma_{ij}^p}\le\frac{20}{\delta^p}\quad(p=3,4),
\end{equation}
where the second bound uses $\gamma_{ij}\ge9\delta/10$.

\emph{Step 3: the tangential equation.} For $i\ne j$ let $d_{ij}\in(0,2\pi)$ represent $\theta_j-\theta_i$. Then $\gamma_{ij}=2\sin(d_{ij}/2)$ and $q_i\wedge D(q_j-q_i)=r_ir_j\sin d_{ij}/l_{ij}^3=r_ir_j\gamma_{ij}^3K(d_{ij})/l_{ij}^3$. Therefore~\eqref{eq:wedge} reads
\begin{equation}\label{eq:tangential}
 \sum_{j\ne i}\big[C_{ij}K(d_{ij})-B_{ij}\sin d_{ij}\big]=0,\qquad C_{ij}=\frac{r_ir_j\gamma_{ij}^3}{l_{ij}^3}=\frac{(1+\chi_{ij})^{-3/2}}{\sqrt{r_ir_j}},\quad B_{ij}=\hl r_ir_j,
\end{equation}
with $\chi_{ij}=(r_i-r_j)^2/(r_ir_j\gamma_{ij}^2)$. By~\eqref{eq:rho}--\eqref{eq:twenty}, $\chi_{ij}\le(10\tau)^2(10/9)^4$. Since $(1+\chi)^{-3/2}\ge1-3\chi/2$ and $1/(1-\rho)\le1+11\tau$, we have
\[
 1-\tau\le C_{ij}\le1+11\tau,\qquad |B_{ij}-1|\le38\tau ,
\]
using $B_{ij}\ge(1-18\tau)(1-10\tau)^2$ for the last lower bound.

\emph{Step 4: the largest gap is less than $\pi/3$.} Suppose $s\ge\pi/3$ and cut the circle as in Section~\ref{ssec:large}. Lemmas~\ref{lem:SU} and~\ref{lem:subsets} give $S(X)>NM(X)/648$. Summing~\eqref{eq:tangential} with weights $-x_i$ and pairing opposite terms gives
\[
 0=(1-\tau)S(X)+\sum_{i<j}d_{ij}\big[(C_{ij}-1+\tau)K(d_{ij})-(B_{ij}-1+\tau)\sin d_{ij}\big].
\]
The lower bound on $C_{ij}$ keeps the singular part of $K$ favourable. In fact $K(d_{ij})\ge-1$ since $d_{ij}=x_j-x_i\le5\pi/3$ and $\sin^2(d_{ij}/2)\ge1/4$ whenever $\cos(d_{ij}/2)<0$ in this range. Since $0\le C_{ij}-1+\tau\le12\tau$ and $|B_{ij}-1+\tau|\le39\tau$, each bracket is at least $-60\tau$. The triangle inequality at a median gives $\sum_{i<j}d_{ij}\le(N-1)M(X)$. Hence
\[
 0\ge(1-\tau)S(X)-60\tau\sum_{i<j}d_{ij}
 >\left(\frac{1-\tau}{648}-60\tau\right)NM(X)>0 ,
\]
a contradiction.

\emph{Step 5: the radial equation.} Now $s<\pi/3$. Rotating the configuration (which preserves~\eqref{eq:newton}), we may assume that $\avg{u_i}$ is real and non-negative. Let $z_i$, $V$, $\Gamma$, $W$ refer to the angles $\theta_i$ as in Section~\ref{sec:A}, let $\varrho_0=\avg{\cos\theta_i}$ be the number denoted $r$ there (here $r$ denotes the vector of radii), and let $F_i$ refer to their tangential forces~\eqref{eq:F} (which need not vanish). Let $\bar r=\avg{r_i}$, $\Delta r_i=r_i-\bar r$, $\|x\|^2=\sum_ix_i^2$, $\cW=N^2W$ and $Z=\sum_iz_iF_i$. Since $N^2V=N\|z\|^2$, Lemma~\ref{lem:WrB} and Corollary~\ref{cor:small} give
\begin{equation}\label{eq:twentythree}
 \cW\ge\frac{N\|z\|^2}2,\qquad Z\ge\frac{N\|z\|^2}{170},\qquad \cW=Z+N^2\varrho_0\Gamma\le100\,Z ,
\end{equation}
since $1+170\cdot14/25<100$. We now estimate the fluctuation of the radii in terms of $\cW$.
Let $\nu_i=e^{\ii(\theta_i-z_i)}$; these are the vertices of a regular $N$-gon, and $\sum_i\nu_i=0$. Let $b_{ij}=|\nu_i-\nu_j|$, and for $i<j$ let $\alpha=(j-i)h$, $d=\theta_j-\theta_i$ and $W_{ij}=(d-\alpha)[K(\alpha)-K(d)]\ge0$. As in the proof of Lemma~\ref{lem:WrB}, $\sum_{i<j}W_{ij}=\cW$, since $W_{ij}$ is unchanged when $(d,\alpha)$ is replaced by $(2\pi-d,2\pi-\alpha)$. The function $\gamma(x)=2\sin(x/2)$ is concave on $[0,2\pi]$, so on the interval between $\alpha$ and $d$ it is at least $\min(b_{ij},\gamma_{ij})$; moreover $b_{ij}\ge2\sin(h/2)\ge\min_{k\ne l}\gamma_{kl}\ge9\delta/10$ because the smallest gap is at most $h$. Since $(1/\gamma)'=-K$ and $K^2/G=\cos^2(x/2)/\big(\gamma(x)(1+\cos^2(x/2))\big)\le1/(2\gamma(x))\le1/\delta$ there, the Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:chords}
 \Big(\frac1{\gamma_{ij}}-\frac1{b_{ij}}\Big)^2=\Big(\int_\alpha^dK\Big)^2\le\Big|\int_\alpha^dG\Big|\cdot\Big|\int_\alpha^d\frac{K^2}G\Big|\le\frac{W_{ij}}\delta .
\end{equation}
For $x\in(0,1]^N$ let $\Phi_i(x)=u_i\cdot\big[\sum_{j\ne i}D(x_ju_j-x_iu_i)-\hl\sum_jx_ju_j\big]$; for $x=r$ this is the $\Phi_i(r)$ of~\eqref{eq:radial}. For the constant vector $\bar r\mathbf 1$, $u_i\cdot D(\bar r(u_j-u_i))=-1/(2\bar r^2\gamma_{ij})$, so
\[
 \Phi_i(\bar r\mathbf1)=-\frac1{2\bar r^2}\sum_{j\ne i}\frac1{\gamma_{ij}}-\hl\bar r\,u_i\cdot\sum_ju_j .
\]
Let $\bar\Phi=-\frac1{2\bar r^2}\sum_{j\ne i}b_{ij}^{-1}$, which does not depend on $i$. By the Cauchy--Schwarz inequality in each row and~\eqref{eq:chords}, $\sum_i\big(\sum_{j\ne i}(\gamma_{ij}^{-1}-b_{ij}^{-1})\big)^2\le N\sum_i\sum_{j\ne i}W_{ij}/\delta=2N\cW/\delta$. Also $|\sum_ju_j|=|\sum_j(u_j-\nu_j)|\le\sum_j|z_j|\le\sqrt N\|z\|$, and $N\|z\|\le\sqrt{2N\cW}\le\sqrt{2N\cW/\delta}$ by~\eqref{eq:twentythree}. Using $1/(2\bar r^2)\le1$ and $\hl\bar r\le11/10$ gives
\[
 \|\Phi(\bar r\mathbf1)-\bar\Phi\mathbf1\|
 \le \frac{\sqrt{2N\cW/\delta}}{2\bar r^2}+\hl\bar r N\|z\|\le3\sqrt{N\cW/\delta}.
\]

To vary the radii, observe that both $|r_ju_j-r_iu_i|$ and $|\bar r(u_j-u_i)|$ are at least $9\gamma_{ij}/10$. By Lemma~\ref{lem:Ddiff} the change in each pair force is bounded by $3\gamma_{ij}^{-3}(|\Delta r_i|+|\Delta r_j|)$. The operator norm of a symmetric matrix is at most its largest row sum of absolute values. Applying this to the two terms and using~\eqref{eq:twenty}--\eqref{eq:twentyone}, we find
\[
 \|\Phi(r)-\Phi(\bar r\mathbf1)\|\le\Big(6\max_i\sum_{j\ne i}\gamma_{ij}^{-3}+\hl N\Big)\|\Delta r\|
 \le\frac{130}{\delta^3}\|\Delta r\|.
\]
Let $\psi_\lambda(t)=t^{-2}-\lambda t$; since $\lambda>0$, $\psi_\lambda'\le-2$ on $(0,1]$. By~\eqref{eq:radial}, $\psi_\lambda(r_i)=\eps\Phi_i(r)$. Multiply by $\Delta r_i$ and sum; since $\sum_i\Delta r_i=0$, the constants $\psi_\lambda(\bar r)$ and $\bar\Phi$ may be subtracted, and
\[
\begin{aligned}
 2\|\Delta r\|^2&\le-\sum_i\Delta r_i\big(\psi_\lambda(r_i)-\psi_\lambda(\bar r)\big)=-\eps\sum_i\Delta r_i\big(\Phi_i(r)-\bar\Phi\big)\\
 &\le\eps\|\Delta r\|\Big(\frac{130\|\Delta r\|}{\delta^3}+3\sqrt{N\cW/\delta}\Big).
\end{aligned}
\]
Since $2-130\tau>3/2$, we obtain
\begin{equation}\label{eq:twentyfive}
 \|\Delta r\|\le2\eps\sqrt{N\cW/\delta}.
\end{equation}

\emph{Step 6: the tangential equation.} Multiply~\eqref{eq:tangential} by $\bar r$. If all radii were equal to $\bar r$, then $\bar rC_{ij}=1$. In general,
\begin{equation}\label{eq:twentysix}
\begin{gathered}
 |\bar rC_{ij}-1|\le|\Delta r_i|+|\Delta r_j|+\frac{2(\Delta r_i-\Delta r_j)^2}{\gamma_{ij}^2},\\
 |\bar rB_{ij}-\hl\bar r^3|\le2(|\Delta r_i|+|\Delta r_j|),\qquad |\hl\bar r^3-1|\le50\tau .
\end{gathered}
\end{equation}
For the first inequality put $a=\bar r/\sqrt{r_ir_j}$ and $b=(1+\chi_{ij})^{-3/2}$. Then $|ab-1|\le|a-1|+1-b$. On $[9/10,1]^2$ both partial derivatives of $(x,y)\mapsto\bar r/\sqrt{xy}$ have absolute value at most one. Also $1-b\le3\chi_{ij}/2$ and $3/(2r_ir_j)<2$. The second inequality follows by varying one radius at a time in $\hl\bar r r_ir_j$. For the third, use~\eqref{eq:rho} and $1\ge\bar r^3\ge 1-30\tau$.

Subtract $\bar r$ times~\eqref{eq:tangential} from $F_i$, multiply by $z_i$ and sum over $i$. Writing $1-\bar rB_{ij}=(1-\hl\bar r^3)+(\hl\bar r^3-\bar rB_{ij})$, and using~\eqref{eq:twentysix}, the antisymmetry of $K(d_{ij})$ and $\sin d_{ij}$, $|K(d)|\le\gamma(d)^{-2}$, and $|z_j-z_i|=|d_{ij}-(j-i)h|<2\pi$ for $i<j$, we obtain $Z\le\mathcal E_1+\mathcal E_2+\mathcal E_3$ with
\[
\begin{aligned}
 \mathcal E_1&=\sum_{i<j}|z_j-z_i|\,(\gamma_{ij}^{-2}+2)\,(|\Delta r_i|+|\Delta r_j|),\qquad
 \mathcal E_2=4\pi\sum_{i<j}\frac{(\Delta r_i-\Delta r_j)^2}{\gamma_{ij}^4},\\
 \mathcal E_3&=50\tau\,\Big|\sum_{i<j}(z_j-z_i)\sin d_{ij}\Big| .
\end{aligned}
\]
In $\mathcal E_3$ the absolute value is taken after summation, because the coefficient $1-\hl\bar r^3$ does not depend on the pair.

The weights $\gamma_{ij}^{-2}+2$ in $\mathcal E_1$ have row sums at most $30/\delta^2$ by~\eqref{eq:twenty}--\eqref{eq:twentyone}. Replacing $|z_j-z_i|$ by $|z_j|+|z_i|$ and applying the same matrix norm bound as above gives
\[
 \mathcal E_1\le\frac{60}{\delta^2}\|z\|\|\Delta r\|
 \le 120\sqrt2\,\tau\sqrt\delta\,\cW\le180\tau\cW
\]
by~\eqref{eq:twentythree} and~\eqref{eq:twentyfive}. Next, $(\Delta r_i-\Delta r_j)^2\le2(\Delta r_i^2+\Delta r_j^2)$ gives
\[
 \mathcal E_2\le\frac{160\pi}{\delta^4}\|\Delta r\|^2
 \le640\pi \tau^2 N\delta\,\cW\le\tau\cW ,
\]
since $N\delta<7$ and $\tau\le10^{-5}$. Finally,
\[
 \sum_{i<j}(z_j-z_i)\sin d_{ij}=\sum_jz_j\sum_i\sin(\theta_j-\theta_i).
\]
Each inner sum has magnitude at most $|\sum_i u_i|\le\sqrt N\|z\|$, so $\mathcal E_3\le50\tau N\|z\|^2\le100\tau\cW$. Altogether
\[
 \cW/100\le Z\le300\tau\cW<\cW/100\qquad\text{if }\cW>0.
\]
It follows that $\cW=0$. By~\eqref{eq:twentythree} and~\eqref{eq:twentyfive}, $z=0$ and $\Delta r=0$. All radii equal $R_*=1$ and all angular gaps equal $h$. \qed

\subsection{\texorpdfstring{A weighted cut and the proof of Theorem~\ref{thm:D}}{A weighted cut and the proof of Theorem D}}

\begin{lemma}[Weighted cut]\label{lem:cut}
Let $x_1\le x_2\le\dots\le x_N$ be real numbers and $\varpi_1,\dots,\varpi_N>0$. Every interval of length greater than $2\sum_p\varpi_p$ contains a point $c$, different from all $x_p$, such that
\begin{equation}\label{eq:cut}
 x_p<c<x_t\quad\Longrightarrow\quad x_t-x_p\ge\sum_{k=p}^t\varpi_k .
\end{equation}
\end{lemma}

\begin{proof}
Place closed intervals $\mathcal B_p=[\sigma_p,\sigma_p+\varpi_p]$ from left to right, with $\sigma_1=x_1$ and $\sigma_p=\max(x_p,\sigma_{p-1}+\varpi_{p-1})$; and symmetrically $\mathcal B'_t=[\varsigma_t-\varpi_t,\varsigma_t]$ from right to left, with $\varsigma_N=x_N$ and $\varsigma_t=\min(x_t,\varsigma_{t+1}-\varpi_{t+1})$. Their total length is $2\sum\varpi_p$, so the given interval contains a point $c$ that lies in no $\mathcal B_p$, no $\mathcal B'_t$, and differs from all $x_p$. If $x_p<c$, then $\sigma_p+\varpi_p<c$: by induction on $p$, $\sigma_{p-1}+\varpi_{p-1}<c$ (as $x_{p-1}\le x_p<c$), hence $\sigma_p<c$, and since $c\notin \mathcal B_p$ the whole of $\mathcal B_p$ lies to the left of $c$. Symmetrically, $x_t>c$ implies $\varsigma_t-\varpi_t>c$. If no pair crosses $c$ there is nothing to prove. Otherwise let $p_0$ be the largest index with $x_{p_0}<c$. By construction $\sigma_{p_0}+\varpi_{p_0}\ge x_p+\sum_{k=p}^{p_0}\varpi_k$ for $p\le p_0$ and $\varsigma_{p_0+1}-\varpi_{p_0+1}\le x_t-\sum_{k=p_0+1}^t\varpi_k$ for $t\ge p_0+1$. Since $\sigma_{p_0}+\varpi_{p_0}<c<\varsigma_{p_0+1}-\varpi_{p_0+1}$, \eqref{eq:cut} follows.
\end{proof}

\begin{lemma}\label{lem:crosscut}
Order the satellites by any real coordinates $x_1\le\dots\le x_N$ with $|x_t-x_p|\le l_{pt}$. In every open interval of length $w>0$ one can choose a cut $c$ different from the $x_p$ such that, writing $k=\#\{p:x_p<c\}$,
\[
 \sum_{p\le k<t}l_{pt}^{-2}\le\frac{16Nk\cH_N}{w^2}.
\]
\end{lemma}

\begin{proof}
The aim is to bound the force across the cut \emph{per satellite} on its left. Choose $\varpi_p=w/(4\sqrt{Np})$, so $2\sum_p\varpi_p<w$ because $\sum_{p=1}^N p^{-1/2}<2\sqrt N$. Take $c$ as in Lemma~\ref{lem:cut}. For a crossing pair with $t=p+m$, convexity of $x^{-1/2}$ gives
\[
 l_{pt}\ge\frac w{4\sqrt N}\sum_{j=p}^{p+m}j^{-1/2}
 \ge\frac{w(m+1)}{4\sqrt{N(p+m/2)}} .
\]
If $k=0$ there are no crossing pairs. Otherwise fix $m$ and put $j=\min(k,m)$. The crossing indices $p$ lie between $k-j+1$ and $k$. Hence
\[
 \sum_{p\le k<p+m}(p+m/2)
 \le\sum_{p=k-j+1}^k(p+m/2)
 =j\Big(k+\frac{m-j+1}{2}\Big)\le k(m+1),
\]
since $j\le k$ and $j\le m$. Thus the pairs of index difference $m$ contribute at most $16Nk/(w^2(m+1))$. Summing over $1\le m<N$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Write $\sigma=N\eps$ so that $|\bar q|\le\sigma$. We first confine the satellites to an annulus. In an interval of width $w$ we can limit the mean force across a cut to $16N\cH_N\eps/w^2$ per satellite, while the central force changes by order $w$ near the unit circle. Balancing these two quantities suggests the cube root. Put
\[
 \kappa=(300N\cH_N\eps)^{1/3}\le\tfrac12,\qquad
 w=\kappa/3,\qquad E_w=\frac{16N\cH_N\eps}{w^2}=\frac{12}{25}\kappa .
\]
We will show that
\begin{equation}\label{eq:annulus}
 1-\kappa<r_i\le1\quad\text{for every }i .
\end{equation}
The choice of $300$ leaves room for the displacement of the centre of mass, since $\sigma\le \kappa^3/300\le \kappa/1200$.

\emph{Two cuts.} Let $B=1-w$ and $A=1-2w$. Choose $i$ with $r_i=1$, put $\mathbf e=u_i$, and apply Lemma~\ref{lem:crosscut} to $x_p=1-\mathbf e\cdot q_p$ in $(0,w)$. On the non-empty side $x_p<c$ we have $r_p\ge\mathbf e\cdot q_p>B$. Take the scalar product of~\eqref{eq:newton} with $\mathbf e$ and average on this side. Internal forces cancel and the remaining satellite forces have average magnitude at most $E_w$ after multiplication by $\eps$. Thus
\[
 \lambda(B-\sigma)\le B^{-2}+E_w .
\]
In particular $\lambda<3$, since $B\ge5/6$, $E_w\le1/4$ and $\sigma\le1/2400$.

If some $r_p\le1-\kappa$, apply the same lemma to $x_p=r_p$ in $(1-\kappa,A)$, again of length $w$. This time take the scalar product with $u_p$ before averaging over the non-empty side $r_p<c$. Internal forces have non-positive sum because
\[
 (u_p-u_t)\cdot(q_t-q_p)=-(r_p+r_t)(1-u_p\cdot u_t)\le0 .
\]
Hence $A^{-2}\le\lambda(A+\sigma)+E_w$. Eliminating $\lambda$ between the two inequalities gives
\[
 \frac{B}{A^2}-\frac{A}{B^2}
 \le E_w(A+B)+\sigma(A^{-2}+B^{-2})\le 2E_w+4\sigma<\kappa .
\]
But the left side is $(B-A)(A^{-2}+(AB)^{-1}+B^{-2})\ge3w=\kappa$. This proves~\eqref{eq:annulus}.

\emph{A pair.} Since $r_p>1/2$ and $0<\lambda<3$, the forces $\mathbf b_p=\eps I_p(q)=D(q_p)-\lambda(q_p-\bar q)$ satisfy
\[
 |\mathbf b_p-\mathbf b_t|\le(16+3)l_{pt}<20l_{pt}\quad(p\ne t)
\]
by Lemma~\ref{lem:Ddiff}. We compare this Lipschitz estimate with the attraction between any two satellites $i,j$ a distance $l=l_{ij}$ apart.

Order the satellites by $x_p=|q_p-q_i|$ and put $\cH=\cH_N$. Apply Lemma~\ref{lem:cut} with equal widths $2l\sqrt\cH$ in $(l,9Nl\sqrt\cH/2)$. This interval has length greater than $4Nl\sqrt\cH$ since $N\sqrt\cH>2$. The set $\cA$ of satellites before the cut contains $i$ and $j$, and its diameter is at most $9Nl\sqrt\cH$. Write $k=|\cA|$. Each crossing pair has $l_{pt}\ge(t-p+1)2l\sqrt\cH$, and at most $m$ pairs cross with $t-p=m$. Thus
\[
 \sum_{p\in\cA,\,t\notin\cA}l_{pt}^{-2}\le\frac1{4l^2\cH}\sum_{m=1}^{N-1}\frac m{(m+1)^2}<\frac1{4l^2}.
\]
Let $\mathbf e=(q_j-q_i)/l$, $\cA_+=\{p\in\cA:\mathbf e\cdot q_p\ge\mathbf e\cdot q_j\}$ and $\cA_-=\cA\setminus\cA_+$; then $j\in\cA_+$ and $i\in\cA_-$. Let $k_\pm=|\cA_\pm|$, $\beta_p=\mathbf 1_{\cA_+}(p)-k_+/k$ and
\[
 \mathcal V=\sum_{p\in\cA}\beta_p\,\mathbf e\cdot\mathbf b_p=\frac{k_+k_-}{k}\,\mathbf e\cdot\big(\langle\mathbf b\rangle_{\cA_+}-\langle\mathbf b\rangle_{\cA_-}\big),
\]
where $\langle\mathbf b\rangle_{\cA_\pm}$ are the averages over $\cA_\pm$. Since $k_+k_-/k\le k/4\le N/4$,
\[
 |\mathcal V|\le\frac N4\cdot20\cdot\operatorname{diam}\cA\le45N^2l\sqrt\cH .
\]
On the other hand $\mathcal V=\eps\sum_{p\in\cA}\beta_p\sum_{t\ne p}\mathbf e\cdot D(q_t-q_p)$. A pair $\{p,t\}\subset\cA$ contributes $\eps(\beta_p-\beta_t)\,\mathbf e\cdot D(q_t-q_p)$: zero if $p,t$ lie in the same part, and $-\eps\,\mathbf e\cdot(q_t-q_p)/l_{pt}^3\le0$ if $p\in\cA_-$, $t\in\cA_+$; the pair $\{i,j\}$ contributes $-\eps/l^2$. Pairs with one member outside $\cA$ contribute at most $\eps/(4l^2)$ in absolute value, since $|\beta_p|\le1$. Hence $\mathcal V\le-\eps/l^2+\eps/(4l^2)$, and so $3\eps/(4l^2)\le45N^2l\sqrt\cH$, i.e.\ $\eps\le60N^2\sqrt\cH\,l^3$. Taking for $\{i,j\}$ a closest pair gives $\delta^3\ge\eps/(60N^2\sqrt{\cH_N})$.

The upper bound for non-regular configurations follows from Theorem~\ref{thm:C}.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:B}}{Proof of Theorem B}}
By Proposition~\ref{prop:limit} the limit points lie on the unit circle and their tangential forces vanish, so $E=0$; by Theorem~\ref{thm:A} all gaps between consecutive limit points equal $2\pi/N$, and the $p_i$ form a regular $N$-gon. For the second statement, $R_*^{(n)}=\max_i|q_i^{(n)}|\to1$ and $\min_{i\ne j}|q_i^{(n)}-q_j^{(n)}|\to\min_{i\ne j}|p_i-p_j|>0$, so $\delta_n$ is bounded below by a positive constant for large $n$, while $\eps_n\to0$. Hence $10^5\eps_n\le\delta_n^3$ for all $n$ from some $n_0$ on, and Theorem~\ref{thm:C} shows that each such configuration is a regular $N$-gon centred at the primary. \qed

\section{Closest approaches for a fixed number of satellites}\label{sec:closest}

In this section we prove Theorem~\ref{thm:E} and Proposition~\ref{prop:rosette}. We write $\sigma=\eps^{1/3}$. As in Section~\ref{sec:positive}, a configuration may be rescaled so that $R_*=1$.

\subsection{The one-dimensional problem}
For $m\ge1$ let $C_m=\{y\in\mathbb R^m:y_1<\dots<y_m\}$ and recall $\mathcal E_m(y)=\frac32\sum_iy_i^2+\sum_{i<j}(y_j-y_i)^{-1}$ on $C_m$. Its partial derivatives are
\begin{equation}\label{eq:Egrad}
 \partial_i\mathcal E_m(y)=3y_i+\sum_{j\ne i}\frac{y_j-y_i}{|y_j-y_i|^3}.
\end{equation}

\begin{lemma}\label{lem:profile1}
$\mathcal E_m$ has a unique minimiser $Y^{(m)}$ on $C_m$, and $\sum_iY^{(m)}_i=0$. For $y\in C_m$,
\begin{equation}\label{eq:Econvex}
 \mathcal E_m(y)\ge\mathcal E_m(Y^{(m)})+\tfrac32|y-Y^{(m)}|^2,\qquad |\nabla\mathcal E_m(y)|\ge3|y-Y^{(m)}| .
\end{equation}
\end{lemma}

\begin{proof}
The set $C_m$ is convex, each $(y_j-y_i)^{-1}$ is convex on it, and $\frac32|y|^2$ has Hessian $3I$. Hence $\mathcal E_m(y')\ge\mathcal E_m(y)+\nabla\mathcal E_m(y)\cdot(y'-y)+\frac32|y'-y|^2$ for $y,y'\in C_m$. Since $\mathcal E_m\to\infty$ at infinity and at the boundary of $C_m$, it attains its minimum at some $Y\in C_m$, where $\nabla\mathcal E_m(Y)=0$. The inequality with $(y,y')=(Y,y)$ gives the first part of~\eqref{eq:Econvex}, and hence uniqueness; adding it to the inequality with $(y,y')=(y,Y)$ gives $\nabla\mathcal E_m(y)\cdot(y-Y)\ge3|y-Y|^2$. Summing~\eqref{eq:Egrad} over $i$ gives $0=3\sum_iY_i$.
\end{proof}

Since $y\mapsto(-y_m,\dots,-y_1)$ preserves $C_m$ and $\mathcal E_m$, uniqueness gives $Y^{(m)}_{m+1-i}=-Y^{(m)}_i$. For $m\ge2$ let $d_m=\min_i(Y^{(m)}_{i+1}-Y^{(m)}_i)$, the least distance between points of $Y^{(m)}$.

\begin{lemma}\label{lem:profile2}
$d_2^3=\frac23$, $d_3^3=\frac5{12}$, and $d_{m+1}<d_m$ for $m\ge2$. Moreover $3d_m^3>8/m^2$ for $m\ge3$.
\end{lemma}

\begin{proof}
Let $y\in C_m$ be critical, $1\le i<m$ and $g=y_{i+1}-y_i$. Each $y_k$ with $k\ne i,i+1$ has a distance $z_k>0$ to the nearer of $y_i,y_{i+1}$. Subtracting the equations $\partial_i\mathcal E_m=0$ and $\partial_{i+1}\mathcal E_m=0$ gives
\begin{equation}\label{eq:gapeq}
 3g=\frac2{g^2}-\sum_{k\ne i,i+1}\phi_g(z_k),\qquad \phi_g(z)=\frac1{z^2}-\frac1{(z+g)^2}.
\end{equation}
The function $\phi_g$ is positive and decreasing in $z>0$, and $\phi_{\alpha g}(\alpha z)=\alpha^{-2}\phi_g(z)$ for $\alpha>0$. By symmetry $Y^{(2)}=(-\frac g2,\frac g2)$ and $Y^{(3)}=(-g,0,g)$, and~\eqref{eq:gapeq} with $i=1$ gives $3g^3=2$ and $3g^3=2-1+\frac14$ respectively.

Let $g_i$ and $g'_i$ be the gaps of $Y^{(m)}$ and $Y^{(m+1)}$, and let $\alpha=\max_{i<m}g'_i/g_i$, attained at $i$. In~\eqref{eq:gapeq} for $Y^{(m+1)}$ and this $i$, a point $y_k$ with $k\le m$ has distance $z'_k\le\alpha z_k$, where $z_k$ is the corresponding distance in $Y^{(m)}$, so $\phi_{g'_i}(z'_k)\ge\phi_{\alpha g_i}(\alpha z_k)=\alpha^{-2}\phi_{g_i}(z_k)$; the point $y_{m+1}$ contributes a further positive term. Hence $3\alpha g_i<\alpha^{-2}(2g_i^{-2}-\sum_k\phi_{g_i}(z_k))=3\alpha^{-2}g_i$, so $\alpha<1$. Taking $i$ with $g_i=d_m$ gives $d_{m+1}\le g'_i<d_m$.

Now let $g_i=d:=d_m$ in $Y^{(m)}$. A point $k$ steps away from the pair has $z\ge kd$, so~\eqref{eq:gapeq} and telescoping give
\[
 3d^3\ge2-\Big(1-\frac1{i^2}\Big)-\Big(1-\frac1{(m-i)^2}\Big)=\frac1{i^2}+\frac1{(m-i)^2}\ge\frac8{m^2}.
\]
If $3d^3=8/m^2$, then every $z$ equals $kd$, so all gaps equal $d$, and~\eqref{eq:gapeq} with $i=1$ gives $3d^3=1+(m-1)^{-2}>1>8/m^2$ for $m\ge3$, a contradiction.
\end{proof}

\subsection{Groups on the scale of the closest pair}\label{ssec:groups}
In this subsection and the next, $N\ge9$, $\eps_n\to0$, and $q^{(n)}$ are central configurations with satellites of mass $\eps_n$, multipliers $\lambda_n$ and $R_*=1$, none of them a regular $N$-gon centred at the primary, such that $q^{(n)}_i\to p_i$ for every $i$. We drop the index $n$ and write $r_i=|q_i|$, $u_i=q_i/r_i$, and $O(\cdot)$ for bounds that hold for all large $n$ with constants independent of $n$. By Theorems~\ref{thm:C} and~\ref{thm:D}, whose hypothesis $2400N\cH_N\eps_n\le1$ holds for large $n$,
\begin{equation}\label{eq:scale}
 \sigma/(60N^2\sqrt{\cH_N})^{1/3}\le\delta<50\,\sigma .
\end{equation}
Since $|q_j-q_i|\ge\delta$, this gives $\eps|I_i(q)|\le N\eps\delta^{-2}=O(\sigma)$.

\begin{lemma}\label{lem:radii}
$\lambda=1+O(\sigma)$ and $1-r_i=O(\sigma)$ for every $i$. In particular $|p_i|=1$.
\end{lemma}

\begin{proof}
Let $r_k=1$. By Lemma~\ref{lem:lambdapos} and the scalar product of~\eqref{eq:newton} with $u_k$, $1=\lambda(1-u_k\cdot\bar q)+O(\sigma)$, and $|\bar q|\le N\eps$; hence $\lambda=1+O(\sigma)$. For any $i$ the same scalar product gives $r_i^{-2}=\lambda r_i+O(\sigma)$. Thus $r_i\ge\frac12$ for large $n$, and $r_i^{-2}-r_i=(1-r_i)(1+r_i+r_i^2)r_i^{-2}\ge3(1-r_i)\ge0$, so $1-r_i=O(\sigma)$.
\end{proof}

Call $i,j$ \emph{grouped} if $p_i=p_j$. The groups are the classes of this relation; their limits are distinct points of the unit circle, so there is $\eta>0$ with $|q_i-q_j|\ge\eta$ for $i,j$ in different groups and large $n$.

\begin{lemma}\label{lem:group}
Let $G$ be a group with $m\ge2$ members. Then, for large $n$, the radii $r_i$, $i\in G$, are distinct. List them increasingly as $r_{i_1}<\dots<r_{i_m}$ and put $v_l=(r_{i_l}-1)/\sigma$ and $\bar v=\frac1m\sum_lv_l$. Then $|v-\bar v\mathbf 1-Y^{(m)}|=O(\sigma)$ and $\min_{i\ne j\in G}|q_i-q_j|=\sigma d_m+O(\sigma^2)$.
\end{lemma}

\begin{proof}
Let $i,j\in G$ be the first and last members of $G$ in the counterclockwise order on a short arc containing $G$, and let $\Delta=o(1)$ be the angle between them. For $k\in G$ the wedge $q_i\wedge q_k$ is non-negative, and for $k\notin G$ we have $|q_i\wedge D(q_k-q_i)|\le\eta^{-2}$. By~\eqref{eq:wedge} the sum $q_i\wedge I_i(q)$ is bounded, so
\[
 \frac{r_ir_j\sin\Delta}{|q_j-q_i|^3}=q_i\wedge D(q_j-q_i)=O(1).
\]
As $|q_j-q_i|\le|r_j-r_i|+\Delta=O(\sigma)+\Delta$ and $(a+b)^3\le4a^3+4b^3$, this gives $\Delta\le C(\sigma^3+\Delta^3)$, and since $\Delta\to0$, $\Delta=O(\sigma^3)$. For $k,l\in G$ the angle $\alpha$ between $q_k$ and $q_l$ is at most $\Delta$, and
\begin{equation}\label{eq:inner}
 |q_k-q_l|^2=(r_k-r_l)^2+2r_kr_l(1-\cos\alpha)=(r_k-r_l)^2+O(\sigma^6).
\end{equation}
As $|q_k-q_l|\ge\delta$, \eqref{eq:scale} gives $|r_k-r_l|\ge\delta/2$ for $k\ne l$, and then $|q_k-q_l|=|r_k-r_l|(1+O(\sigma^4))$.

Take the scalar product of~\eqref{eq:newton} with $u_i$, $i\in G$. Since $u_i\cdot(q_k-q_i)=r_k-r_i+O(\sigma^6)$, the terms with $k\in G$ contribute $\eps(r_k-r_i)/|r_k-r_i|^3+O(\sigma^4)$, and the others $O(\eps)$. Write $\lambda=1+\sigma\mu$, and for $i=i_l$ write $v_i$ for $v_l$, so that $r_i=1+\sigma v_i$. Then
\[
 1-2\sigma v_i+O(\sigma^2)=1+\sigma\mu+\sigma v_i+\sigma\sum_{k\in G,k\ne i}\frac{v_k-v_i}{|v_k-v_i|^3}+O(\sigma^2).
\]
By~\eqref{eq:Egrad} this says $\partial_l\mathcal E_m(v)+\mu=O(\sigma)$ for each $l$. Since $\partial_l\mathcal E_m(v)-3\bar v=\partial_l\mathcal E_m(v-\bar v\mathbf 1)$ and $\sum_l\partial_l\mathcal E_m(v)=3m\bar v$, subtracting the mean over $l$ gives $\nabla\mathcal E_m(v-\bar v\mathbf 1)=O(\sigma)$. As $v-\bar v\mathbf 1\in C_m$, Lemma~\ref{lem:profile1} gives the first claim, and with~\eqref{eq:inner} the second.
\end{proof}

\begin{proposition}\label{prop:groups}
At least one group has two or more members, and $\delta/\sigma\to d_m$, where $m$ is the largest number of members of a group.
\end{proposition}

\begin{proof}
Pairs in different groups have distance at least $\eta$, while $\delta=O(\sigma)$ by~\eqref{eq:scale}. Hence the closest pair lies in a group, and by Lemma~\ref{lem:group}, $\delta/\sigma$ tends to the least $d_{m'}$ over the groups with $m'\ge2$ members. This is $d_m$ by Lemma~\ref{lem:profile2}.
\end{proof}

\subsection{Closest pairs in groups of two}
\begin{lemma}\label{lem:pair}
If every group has at most two members, then $\delta^3/\eps<\frac23$ for all large $n$.
\end{lemma}

\begin{proof}
Let $\{+,-\}$ be a closest pair, with $r_+>r_-$, $g=r_+-r_-$ and angle $\Delta$ between $q_\pm$. By the proof of Lemma~\ref{lem:group}, $g\ge\delta/2$ and $\Delta=O(\sigma^3)$, and every other satellite has distance at least $\eta$ from $q_\pm$. Subtract the scalar product of~\eqref{eq:newton} with $u_-$ from that with $u_+$. On the left, $r_+^{-2}-r_-^{-2}=-g(r_++r_-)/(r_+^2r_-^2)$. The mutual attraction contributes
\[
 \eps\,\frac{(r_-\cos\Delta-r_+)-(r_+\cos\Delta-r_-)}{\delta^3}=-\eps g\,\frac{1+\cos\Delta}{\delta^3}.
\]
For another satellite $k$, Lemma~\ref{lem:Ddiff} and $|u_+-u_-|\le\Delta$ give $|u_+\cdot D(q_k-q_+)-u_-\cdot D(q_k-q_-)|\le2\eta^{-3}\delta+\eta^{-2}\Delta=O(g)$, and $|(u_+-u_-)\cdot\bar q|\le N\eps\Delta$. Dividing by $-g$,
\[
 \eps\,\frac{1+\cos\Delta}{\delta^3}=\lambda+\frac{r_++r_-}{r_+^2r_-^2}+O(\eps).
\]
By Lemma~\ref{lem:lambdapos}, $\lambda\ge1/(1+N\eps)$. Since $r_+\le1$ and $r_-\le1-g$, the fraction is at least $(1-g)^{-2}+(1-g)^{-1}\ge2+3g$. As $g\ge\delta/2$ is of order $\sigma$, the right side exceeds $3$ for large $n$, and $\delta^3/\eps<(1+\cos\Delta)/3\le\frac23$.
\end{proof}

\subsection{Realisation}
\begin{proposition}\label{prop:realise}
Let $2\le m\le N$. There are $\sigma_0>0$ and, for $0<\sigma<\sigma_0$, central configurations with multiplier $1$ and satellites of mass $\sigma^3$ such that $\delta/\sigma\to d_m$ as $\sigma\to0$.
\end{proposition}

\begin{proof}
For $\lambda=1$ and $\eps=\sigma^3$, the equations~\eqref{eq:newton} say that the configuration is a critical point of
\[
 \Phi(q)=\sum_i\Big(\frac1{|q_i|}+\frac{|q_i|^2}2\Big)+\eps\sum_{i<j}\frac1{|q_i-q_j|}-\frac{\eps\,|\sum_iq_i|^2}{2(1+N\eps)},
\]
since the gradient of $\Phi$ in $q_i$ is $-D(q_i)+q_i-\bar q+\eps I_i(q)$. Let $N-m=2b+e$ with $e\in\{0,1\}$. For $y\in C_m$, $w\in\mathbb R^b$, $w'\in\mathbb R^e$ and $0<\theta_1<\dots<\theta_b<\pi$ put
\[
 q_l=1+\sigma y_l\ (l\le m),\qquad q_{m+k}=e^{\ii\theta_k}(1+\sigma w_k),\quad q_{m+b+k}=\overline{q_{m+k}}\ (k\le b),
\]
and, if $e=1$, $q_N=-(1+\sigma w')$. When $b=0$ there are no angles $\theta$, and when $e=0$ there is no $w'$. Let $F(x)=\Phi(q)$ for $x=(y,w,w',\theta)$. The configuration $q$ is invariant under complex conjugation combined with a permutation $\iota$ of the indices, so the gradients $\gamma_i$ of $\Phi$ in $q_i$ satisfy $\gamma_{\iota(i)}=\bar\gamma_i$. In particular $\gamma_l$ is real for $l\le m$ and for $l=N$ if $e=1$. Since $\partial F/\partial y_l=\sigma\gamma_l\cdot1$, $\partial F/\partial w_k=2\sigma\gamma_{m+k}\cdot e^{\ii\theta_k}$, $\partial F/\partial\theta_k=2(1+\sigma w_k)\,\gamma_{m+k}\cdot\ii e^{\ii\theta_k}$ and $\partial F/\partial w'=-\sigma\gamma_N\cdot1$, every critical point of $F$ gives a central configuration.

For $l\le m$ let $\alpha_l=0$, and let $\alpha_{m+k}=\theta_k$, $\alpha_{m+b+k}=-\theta_k$ and $\alpha_N=\pi$ if $e=1$. With $g(t)=\frac1{1+t}+\frac{(1+t)^2}2=\frac32+\frac32t^2-t^3+\frac{t^4}{1+t}$, with $\sigma^3/(\sigma|y_j-y_i|)=\sigma^2/|y_j-y_i|$ inside the first group, and with $|q_i-e^{\ii\alpha_i}|\le\sigma|x|$, we obtain
\begin{equation}\label{eq:Fexp}
 F(x)=\frac{3N}2+\sigma^2P(y,w,w')+\sigma^3\big(W(\theta)+c(y,w,w')\big)+\sigma^4R(\sigma,x),
\end{equation}
where $P=\mathcal E_m(y)+3|w|^2+\frac32|w'|^2$, $c=-\sum_ly_l^3-2\sum_kw_k^3-w'^3-\frac N2-\frac{m(m-1)}2$,
\[
 W(\theta)=\sum_{i<j,\ \max(i,j)>m}\Big(\frac1{|e^{\ii\alpha_i}-e^{\ii\alpha_j}|}-\cos(\alpha_i-\alpha_j)\Big),
\]
and $R$ is bounded on $(0,\sigma_1]\times \mathcal K$ for every compact set $\mathcal K$ of parameters with $y\in C_m$ and $0<\theta_1<\dots<\theta_b<\pi$, for some $\sigma_1>0$ depending on $\mathcal K$.

The function $W$ tends to $+\infty$ as $\theta$ approaches the boundary of $\{0<\theta_1<\dots<\theta_b<\pi\}$, since two of the points $e^{\ii\alpha_i}$ with $\max(i,j)>m$ then collide. So $W$ attains its minimum $W_0$ at some $\theta^0$, and $\Theta=\{W\le W_0+1\}$ is compact. Let $Y=Y^{(m)}$, $\rho=\min(1,d_m/4)$, $\tau(x)^2=|y-Y|^2+2|w|^2+|w'|^2$, and $\mathcal K=\{\tau\le\rho,\ \theta\in\Theta\}$; points of $\mathcal K$ have $y\in C_m$ with gaps at least $d_m/2$. Let $x_0=(Y,0,0,\theta^0)$, let $L$ be a Lipschitz constant of $c$ on $\mathcal K$ and $M$ a bound of $|R|$. By~\eqref{eq:Econvex}, for $x\in \mathcal K$,
\[
 F(x)-F(x_0)\ge\tfrac32\sigma^2\tau^2+\sigma^3\big(W(\theta)-W_0-L\tau\big)-2M\sigma^4 .
\]
On the boundary of $\mathcal K$ either $\tau=\rho$, or $W(\theta)=W_0+1$; in the second case either $L\tau\le\frac12$ or $\tau>1/(2L)$. In all cases the right side is positive for small $\sigma$. Hence the minimum of $F$ on $\mathcal K$ is attained at an interior point $x_\sigma$, which is a critical point of $F$, and $q$ is a central configuration. From $F(x_\sigma)\le F(x_0)$ we get $\frac32\tau^2\le\sigma L\tau+2M\sigma^2$, so $\tau(x_\sigma)=O(\sigma)$. The distances within the first group are $\sigma|y_j-y_i|$, the others are bounded below, and $R_*=1+O(\sigma)$. Hence $\delta/\sigma\to\min_l(Y_{l+1}-Y_l)=d_m$.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:E}}{Proof of Theorem E}}
Lemma~\ref{lem:profile2} gives the stated properties of the numbers $d_m$.

(i) Rescale to $R_*=1$; then Proposition~\ref{prop:groups} applies.

(ii) Take $\sigma_n\to0$ in Proposition~\ref{prop:realise}. These configurations have $\delta\to0$, while a regular $N$-gon has $\delta=2\sin(\pi/N)$, so they are not regular for large $n$.

(iii) Suppose there are non-regular configurations with $\eps_n\to0$ and $\delta_n^3/\eps_n\ge\frac23$. After rescaling to $R_*=1$ and passing to a subsequence, the positions converge. If a group has three or more members, then $\delta_n^3/\eps_n\to d_m^3\le d_3^3=\frac5{12}$ by Proposition~\ref{prop:groups}; otherwise Lemma~\ref{lem:pair} applies. Both contradict the assumption. Likewise, if $\delta_n^3/\eps_n\le8/(3N^2)$, then $\delta_n^3/\eps_n\to d_m^3\ge d_N^3>8/(3N^2)$ by Lemma~\ref{lem:profile2}, a contradiction. \qed

\subsection{A growing number of satellites}
\begin{proposition}\label{prop:rosette}
For every large $n$ there are $\eps_n>0$ and a central configuration of the primary and $N=2n$ satellites of mass $\eps_n$, whose satellites are not the vertices of a regular polygon centred at the primary, such that $N\cH_N\eps_n\to0$ and
\[
 \frac{\delta^3}{\eps_n}\longrightarrow\frac{32}3\sum_{j\ge0}\big(3+(2j+1)^2\big)^{-3/2}>\frac43 .
\]
\end{proposition}

\begin{proof}
Let $h=\pi/n$, $0<r<1$, and place satellites at $e^{2\ii kh}$ and $re^{\ii(2k+1)h}$, $0\le k<n$. Then $\bar q=0$. The reflection in the line through a satellite preserves the configuration, so $I_i(q)$ is parallel to $q_i$. Let $\phi_j=(2j+1)h$, $c_j=\cos\phi_j$, $L_j=|1-re^{\ii\phi_j}|$ and $A_n=\frac14\sum_{k=1}^{n-1}1/\sin(kh)$. A neighbour on the same ring at angle $2kh$ contributes $-1/(4\rho^2\sin kh)$ to the radial component of $I_i$ on the ring of radius $\rho$. Hence~\eqref{eq:newton} holds if and only if, on the two rings,
\[
 \lambda=1+\eps A_n+\eps\sum_{j<n}\frac{1-rc_j}{L_j^3}=\frac{1+\eps A_n}{r^3}+\eps\sum_{j<n}\frac{1-c_j/r}{L_j^3}.
\]
Eliminating $\lambda$, these hold for some $\lambda$ if
\begin{equation}\label{eq:rosette}
 \frac1\eps=\frac{r^2(1+r)}{1+r+r^2}\sum_{j<n}\frac{c_j}{L_j^3}-A_n
\end{equation}
is positive. Take $r=1-\sqrt3\,h$. For fixed $j$, $L_j^2=(1-r)^2+2r(1-c_j)$ gives $L_j/h\to(3+(2j+1)^2)^{1/2}$. The angles $\phi_j$ and $\phi_{n-1-j}=2\pi-\phi_j$ have the same $c_j$ and $L_j$. For $\phi_j\le\pi$, $2\sin(\phi_j/2)\le L_j+(1-r)\le2L_j$ gives $h^3/L_j^3\le(\pi/(2j+1))^3$, and a possible term with $\phi_j=\pi$ is $O(h^3)$ after multiplication by $h^3$. By dominated convergence, $h^3\sum_jc_j/L_j^3\to2\sum_{j\ge0}(3+(2j+1)^2)^{-3/2}$. Also $A_n=O(n\log n)$ by $\sin x\ge2x/\pi$ on $[0,\pi/2]$. Hence $h^3/\eps\to\frac43\sum_{j\ge0}(3+(2j+1)^2)^{-3/2}>0$, so $\eps>0$ is defined by~\eqref{eq:rosette} for large $n$, $\eps=O(n^{-3})$ and $N\cH_N\eps\to0$. The least distance is $\min(2r\sin h,L_0)$, and both terms divided by $h$ tend to $2$. Thus $\delta^3/\eps\to8\cdot\frac43\sum_j(3+(2j+1)^2)^{-3/2}$; the term $j=0$ alone gives $\frac43$. The satellites lie at two different distances from the primary, so they are not the vertices of a regular polygon centred at the primary.
\end{proof}

\section{Formalization}\label{sec:formal}
{\sloppy Theorems~\ref{thm:A}--\ref{thm:E}, Proposition~\ref{prop:rosette}, and the statement of Proposition~\ref{prop:regular} that the regular $N$-gon is a central configuration have been formalized in the proof assistant Lean~4 with the Mathlib library (Lean v4.37.0-rc1, Mathlib commit \texttt{31ce06ea}). The source code is available at \url{https://github.com/andersonwu2000/Asterism-formalizations/tree/acs14-v1/projects/acs14}; paths below are relative to that directory. The formal statements are collected in the file \texttt{lean/ACS14/Main.lean}: \texttt{ACS14.Main.target3\_gap} states $0\le s-h\le84E$ and \texttt{ACS14.Main.target3\_gap\_strict} the strict inequality for $E>0$, and \texttt{ACS14.Main.target3\_rms} and \texttt{ACS14.Main.target3\_rms\_170} are the two bounds of the second inequality of Theorem~\ref{thm:A}; \texttt{ACS14.Main.target1} states that for $N\ge9$ every non-coalescent limit, normalised as in Theorem~\ref{thm:B}, is a regular $N$-gon, and \texttt{ACS14.Main.target2} that the configurations of the sequence are eventually regular $N$-gons centred at the primary; \texttt{ACS14.Main.target4} is Theorem~\ref{thm:C}; \texttt{ACS14.Main.target5\_lower} is the lower bound of Theorem~\ref{thm:D}, and \texttt{ACS14.Main.target5} gives both bounds of Theorem~\ref{thm:D} for a configuration that is not a regular $N$-gon centred at the primary; \texttt{ACS14.Main.targetE1}, \texttt{ACS14.Main.targetE2} and \texttt{ACS14.Main.targetE3} are parts (i)--(iii) of Theorem~\ref{thm:E}, and \texttt{ACS14.Main.targetE\_dgap} states the properties of the numbers $d_m$ in Lemma~\ref{lem:profile2}; \texttt{ACS14.Main.targetF} and \texttt{ACS14.Main.targetF\_gt} are Proposition~\ref{prop:rosette}; and \texttt{ACS14.Main.target6} states that the regular $N$-gon is a central configuration for every $\eps>0$ (Proposition~\ref{prop:regular}). The file \texttt{Paper.lean} lists the Lean declarations for each numbered result of this paper, and \texttt{REVIEW.md} gives the definitions on which the formal statements of the main theorems depend. The formal proofs follow the proofs of this paper, except that some intermediate estimates are proved with other constants or by other elementary inequalities, among them the trigonometric bounds in the proof of Lemma~\ref{lem:fifth}; \texttt{Paper.lean} records where a formal statement differs from the printed one.\par}

\appendix

\section{The fifth derivative}\label{app:fifth}

\begin{lemma}\label{lem:fifth}
$H^{(5)}(x)<0$ for $0<x\le R$.
\end{lemma}

\begin{proof}
Let $J_0(x)=xK(x)$, so that $H=J_0-x\sin x-\frac65\cos(\omega x)$. By Lemma~\ref{lem:series}, $J_0(x)=\sum_{j\in\mathbb Z}(-1)^jx/(x+2\pi j)^2$ may be differentiated termwise, and
\[
 \frac{\mathrm d^5}{\mathrm dx^5}\,\frac x{(x+y)^2}=\frac{120(5y-x)}{(x+y)^7}.
\]
The term $j=0$ contributes $-120/x^6$ to $J_0^{(5)}$. With $y=2\pi k$, the terms $j=-k$ and $j=k$, $k\ge1$, contribute to $-J_0^{(5)}$ the two alternating series
\[
 \sum_{k\ge1}(-1)^{k+1}\frac{120(5y+x)}{(y-x)^7},\qquad \sum_{k\ge1}(-1)^{k+1}\frac{120(5y-x)}{(y+x)^7},
\]
whose terms decrease in absolute value as $y$ increases (for $0<x<2\pi\le y$). The second sum is non-negative. In the first, the ratio of the second term to the first is
\[
 \frac{20\pi+x}{10\pi+x}\Big(\frac{2\pi-x}{4\pi-x}\Big)^7<\frac2{2^7}=\frac1{64},
\]
so the first sum is at least $\frac{63}{64}P_5(x)$, where $P_5(x)=120(10\pi+x)/(2\pi-x)^7$. Therefore $-J_0^{(5)}(x)\ge\frac{120}{x^6}+\frac{63}{64}P_5(x)$. Next, with $C_5=\frac65\omega^5=\frac{729}{80}$, $B_0(x)=\sqrt{25+x^2}$ and $\psi(x)=x+\arctan(x/5)$,
\[
 \mathcal E(x):=H^{(5)}(x)-J_0^{(5)}(x)=C_5\sin(\omega x)-5\sin x-x\cos x=C_5\sin(\omega x)-B_0(x)\sin\psi(x).
\]
It suffices to show $\mathcal E(x)<\frac{120}{x^6}+\frac{63}{64}P_5(x)$.

If $0<x\le\pi/\omega$, then $x\le\psi(x)\le\frac65x<\omega x\le\pi$. As $\sin y/y$ decreases on $(0,\pi]$, $\sin\psi(x)\ge\frac{\psi(x)}{\omega x}\sin(\omega x)\ge\frac1\omega\sin(\omega x)$, so, using $B_0\ge5$ and $\sin y\le\pi-y$ on $[0,\pi]$,
\[
 \mathcal E(x)\le\Big(C_5-\frac5\omega\Big)\sin(\omega x)\le\Big(C_5-\frac5\omega\Big)(\pi-\omega x).
\]
The function $x^6(\pi-\omega x)$ is maximal at $x=6\pi/(7\omega)$, so $x^6\mathcal E(x)\le(C_5-\frac5\omega)\frac\pi7\big(\frac{6\pi}{7\omega}\big)^6<120$. If $\pi/\omega\le x\le\frac{5\pi}6$, then $0<\psi(x)\le\psi(\frac{5\pi}6)<\pi\le\omega x\le2\pi$, so $\mathcal E(x)\le0$. If $\frac{5\pi}6\le x\le\frac{7\pi}6$, then $\sin(\omega x)\le-1/\sqrt2$ and $\mathcal E(x)\le-C_5/\sqrt2+B_0(\frac{7\pi}6)<0$ by squaring.

If $b_0=\frac{7\pi}6\le x\le R$, then $\mathcal E(x)\le C_5\sin(\omega x)+B_0(x)$; the right side is negative at $b_0$ and its derivative is less than $C_5\omega+1<15$, so $\mathcal E(x)<15(x-b_0)$. Put $w=(x-b_0)/(2\pi-b_0)\in[0,\frac35]$. Then $2\pi-x=(1-w)(2\pi-b_0)$ and $\frac{63}{64}P_5(x)\ge\frac{63\,P_5(b_0)}{64(1-w)^7}>\frac4{(1-w)^7}$. The function $w(1-w)^7$ attains its maximum $\frac18(\frac78)^7<\frac1{16}$ at $w=\frac18$, so
\[
 15(x-b_0)=15\cdot\frac{5\pi}6\,w<\frac{15}{16}\cdot\frac{5\pi}6\cdot\frac1{(1-w)^7}<\frac4{(1-w)^7}. \qedhere
\]
\end{proof}

\section{Values and slopes at the reference distances}\label{app:enclose}
The following bounds suffice for the sign comparisons in Sections~\ref{sec:ref} and~\ref{sec:nine}. We first bound the two angles that enter all the calculations.
\begin{lemma}\label{lem:angles}
Let $B_m(z)=\sum_{k=0}^m(-1)^kz^{2k+1}/(2k+1)$. We have
\[
 2B_5(1/4)<a<2B_6(1/4),\qquad
 6a+4B_3(5/99)<\pi<6a+4B_2(5/99).
\]
In particular $333/106<\pi<355/113$.
\end{lemma}
\begin{proof}
Since $(4+\ii)^3=52+47\ii$ and $0<3a/2<\pi/4$, the tangent of $\pi/4-3a/2$ is $(52-47)/(52+47)=5/99$. Apply the alternating series for the arctangent at the two arguments.
\end{proof}

\begin{table}[h!]
\centering\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$j$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$\\
\midrule
$\lfloor10^4\eta_j\rfloor$ & $8993$ & $414$ & $-1453$ & $-2420$ & $-2947$ & $-1568$ & $3462$ & $12135$\\
$\lfloor10^4p_j\rfloor$ & $-39060$ & $-6799$ & $-2252$ & $-1797$ & $196$ & $6099$ & $14498$ & $19684$\\
\bottomrule
\end{tabular}
\caption{Values and slopes of $H$ at the eight reference distances $ja$.}
\label{tab:ref}
\end{table}

\begin{lemma}\label{lem:table}
Table~\ref{tab:ref} gives the indicated integer parts.
\end{lemma}
\begin{proof}
Write $m+\ii n=(4+\ii)^j$ and $\rho=17^{j/2}$. Then $\ch+\ii\sh=(m+\ii n)/\rho$ at $x=ja$. In~\eqref{eq:HP} use
\[
 \sin x=\frac{2mn}{17^j},\qquad \cos x=\frac{m^2-n^2}{17^j},\qquad
 K(x)=\frac{m\rho}{4n^2},\qquad G(x)=\frac{(17^j+m^2)\rho}{8n^3}.
\]
Also $e^{3\ii x/2}=(m+\ii n)^3\rho/17^{2j}$. Thus each entry before rounding is affine in each of $x,\rho$ separately. Evaluate at the endpoints of the bounds in Lemma~\ref{lem:angles} for $x$ and use $\rho=17^{\lfloor j/2\rfloor}$ times either $1$ or $\sqrt{17}$, enclosing the square root between successive multiples of $10^{-6}$ by squaring. All corner values give the indicated integers. For example the first slope is
\[
 p_1=\sqrt{17}-\frac8{17}-a\Big(\frac{33\sqrt{17}}8+\frac{15}{17}\Big)+\frac{9\cdot47}{85\sqrt{17}} .\qedhere
\]
\end{proof}

All comparisons in Sections~\ref{sec:ref} and~\ref{sec:nine} use the same data. A table entry $n$ puts the corresponding value or slope in $[n/10^4,(n+1)/10^4]$. Use Lemma~\ref{lem:angles} for $a,\pi$. In a square root, round the lower endpoint down and the upper endpoint up to multiples of $10^{-6}$ by squaring. At the other angles the half-angle formulas suffice. In particular at $x=R-\pi/4$ one can take
\[
 \ch=-\sqrt{(1+\cos x)/2},\qquad \sh=\sqrt{(1-\cos x)/2},
 \qquad \cos x=(\sqrt2-\sqrt6)/4 .
\]

\section*{Author contributions}
AI agents developed the mathematical arguments and prepared the Lean formalization and this manuscript under the coordination of the author, who is responsible for its content.

\end{document}